\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}
\newtheorem{innernamedthm}{Theorem}
\newenvironment{namedthm}[1]{\renewcommand\theinnernamedthm{#1}\innernamedthm}{\endinnernamedthm}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cK}{\mathbb{K}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cB}{\mathfrak{B}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\den}{\operatorname{den}}
\newcommand{\topx}{\operatorname{top}}
\newcommand{\botx}{\operatorname{bot}}
\newcommand{\CB}{\mathrm{CB}}
\newcommand{\cb}{\mathrm{cb}}
\newcommand{\crit}{\mathrm{crit}}
\newcommand{\Dt}{D_t}
\newcommand{\xt}{x_t}
\newcommand{\dinf}{d_\infty}
\newcommand{\Pt}{\widetilde P}
\newcommand{\Dtil}{\widetilde D}
\newcommand{\Wt}{\widetilde W}
\newcommand{\ct}{\tilde c}
\newcommand{\Gm}{\mathrm{G}}

\begin{document}

\hypersetup{pdftitle={Reciprocal cube sums of Chebyshev-Lucas sequences at rational parameters},pdfauthor={Shawn Krisman}}
\title[Reciprocal cubes at rational parameters]{Reciprocal cube sums of Chebyshev--Lucas sequences at rational
parameters}

\author{Shawn Krisman}


\begin{abstract}
For a real number $t>2$ let $U_0(t)=0$, $U_1(t)=1$, $U_{n+1}(t)=tU_n(t)-U_{n-1}(t)$, and
$Z_3(t)=\sum_{n\ge1}U_n(t)^{-3}$; thus $Z_3(2)=\zeta(3)$. We prove that $Z_3(a/s)$ is irrational for all coprime positive
integers $a,s$ with $a>s^{1+\gamma}+s^{1-\gamma}$, where $\gamma=2.5655544\ldots$. In particular $Z_3(a/2)\notin\QQ$
for every odd $a\ge13$, and $Z_3(52/3)$ and $Z_3(141/4)$ are irrational. Previously only integer $t$ and the
parameters $t=b+1/b$ were treated. For $t=a/s$ with $s\ge2$ the root $x$ of $x+1/x=t$ is a quadratic irrationality that
is not an algebraic integer, and the Galois norm of a Hankel determinant of degree $D$ in $x$ acquires a denominator
$s^{D}$. We pay for it with a Hankel determinant with fewer poles than rows and a centred window. It is reciprocal under
$x\mapsto1/x$, $X\mapsto-X$, so its conjugate is known exactly, and we bound, to order $K^3$, its cyclotomic
denominators, its degree, and its order of vanishing at $x=\infty$. The proof closes if
$2\lambda+\log s/\log x<1$, and we show $\lambda\le0.30511035$. The constant of the cyclotomic bound is an integral evaluated in certified ball
arithmetic.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For a real number $t\ge2$ let $U_0(t)=0$, $U_1(t)=1$ and $U_{n+1}(t)=tU_n(t)-U_{n-1}(t)$, so that $U_n(t)$ is the
Chebyshev polynomial of the second kind $U_{n-1}(t/2)$, and $U_n(t)\ge n$. Put
\[
Z_3(t)=\sum_{n\ge1}\frac1{U_n(t)^3}.
\]
For rational $t$ every term is rational. $Z_3$ is continuous and decreasing on $[2,\infty)$, from $Z_3(2)=\zeta(3)$
towards $1$. Write $t=a/s$ in lowest terms. We prove:

\begin{namedthm}{F}\label{thm:F}
Let $\bar\lambda=0.3051103509$ and $\gamma=1/(1-2\bar\lambda)=2.5655544\ldots$. Let $a,s$ be coprime positive integers
with
\[
a>s^{1+\gamma}+s^{1-\gamma}.
\]
Then $Z_3(a/s)$ is irrational.
\end{namedthm}

Let $x_t>1$ be the root of $x+1/x=t$, i.e.\ of $sx^2-ax+s=0$. Since $x\mapsto x+1/x$ is increasing on $(1,\infty)$, the
hypothesis says exactly $x_t>s^\gamma$. As $1+\gamma<3.5656$ and $s^{1-\gamma}\le1$, it holds whenever
$a>s^{3.5656}+1$.

\begin{corollary}\label{cor:F}
\begin{enumerate}
\item $Z_3(a/2)$ is irrational for every odd $a\ge13$.
\item For $s=3,4,\dots,10$ the least $a$ coprime to $s$ that satisfies the hypothesis of Theorem~\ref{thm:F} is $52$,
$141$, $311$, $599$, $1032$, $1661$, $2527$, $3679$. For instance $Z_3(52/3)$, $Z_3(141/4)$ and $Z_3(311/5)$ are
irrational.
\end{enumerate}
\end{corollary}

\begin{proof}
$f(s):=s^{1+\gamma}+s^{1-\gamma}$ equals $12.177\ldots$ at $s=2$; this gives (1). For (2), $f(3),\dots,f(10)$ are
$50.44$, $140.29$, $310.69$, $595.09$, $1031.01$, $1659.69$, $2525.86$, $3677.54$ (to two decimals), and the listed
values are the least integers above them that are prime to $s$.
\end{proof}

\begin{remark}[Integer parameters]\label{rem:s1}
For $s=1$ the hypothesis reads $a\ge3$, and Theorem~\ref{thm:F} contains the irrationality of $Z_3(P)$ for every integer
$P\ge3$. This is known \cite{KriL}: $U_n(P)$ is then the Lucas sequence of the quadratic unit $(P+\sqrt{P^2-4})/2$
(for $P=3$, $U_n(3)=F_{2n}$), and the proof there is formalised in Lean. The present argument gives a second proof of
that case, with room to spare: the quantity that has to be $<1$ is $2\lambda^+\approx0.61$
(Section~\ref{sec:assembly}).
\end{remark}

\begin{remark}[The parameters $b+1/b$]\label{rem:bb}
If $x_t$ is rational, say $x_t=p/q$ in lowest terms, then $t=p/q+q/p$, so $s=pq$ and $a=p^2+q^2\le s^2+1$. For $s\ge2$
this is below $s^{1+\gamma}$. So for $s\ge2$ no parameter covered by Theorem~\ref{thm:F} has rational $x_t$; in
particular none is of the form $t=b+1/b$ with an integer $b\ge2$, the case treated in \cite{KriB}. For all $t$ in
Theorem~\ref{thm:F}, $x_t$ is a real quadratic irrationality and $\Dt:=a^2-4s^2$ is not a square. (For $s=1$,
$a^2-4$ is a square only for $a=2$.) For example, $13/2$ is not of the form $b+1/b$, since $2b^2-13b+2$ has no
rational root.
\end{remark}

\subsection*{Background}
Irrationality results for sums of reciprocals of recurrence sequences go back to Erd\H{o}s, who proved that
$\sum_n1/(2^n-1)$ is irrational \cite{Erd48}; P.~Borwein extended this to $\sum1/(q^n+r)$ \cite{Bor91}.
Andr\'e-Jeannin proved the irrationality of $\sum1/F_n$ and of the reciprocal sums of a class of Lucas sequences
\cite{AJ89}. For even powers much more is known: such sums are values of quasi-modular forms at algebraic
points, and Duverney, Ke.~Nishioka, Ku.~Nishioka and Shiokawa used Nesterenko's theorem \cite{Nes96} to prove that
$\sum_nF_n^{-2k}$ is transcendental, and similarly for the Lucas numbers and related sequences \cite{DNNS97}.
The odd powers are not known to be of this kind. For the cubes, $Z_3(2)=\zeta(3)$
is irrational by Ap\'ery's theorem \cite{Ape79}; $\sum_nF_n^{-3}$ is irrational \cite{Kri26}; $Z_3(P)$ is irrational for
every integer $P\ge3$ \cite{KriL}; and $Z_3(b+1/b)$ is irrational for every integer $b\ge2$ \cite{KriB}. These proofs
use a Hankel determinant built from a moment functional; the construction descends from an unrefereed, AI-assisted
preprint with a Lean formalisation on $\zeta_{1/p}(3)$ \cite{UPL}. It was conjectured in \cite{KriB} that $Z_3(t)$ is
irrational for every rational $t\ge2$. Theorem~\ref{thm:F} is the first case with $t\notin\ZZ$ and $x_t$ irrational.

\subsection*{Why a rational parameter is harder}
Write $x=x_t$. For integer $t$ the number $x$ is a quadratic unit. One evaluates a Hankel determinant $P(x,X)$ with
integer coefficients at $X=\Xi_t$, where $Z_3(t)=(x-x^{-1})^3\Xi_t$. If $Z_3(t)$ were rational, the Galois norm of a
fixed multiple of $P(x,\Xi_t)$ would be a nonzero integer. Its two factors are the small real value and its conjugate,
and the conjugate is controlled because the conjugate of $x$ is $1/x$. For $t=b+1/b$ the number $x=b$ is rational and
there is no conjugate; \cite{KriB} uses the $b$-adic places instead.

For $t=a/s$ with $s\ge2$ and $\Dt$ not a square, three things change.
\begin{itemize}
\item The recurrence is not integral: $s^{n-1}U_n(a/s)\in\ZZ$, and $x$ is not an algebraic integer, although $sx$ is.
\item The norm of $P(x,\Xi_t)$, with $P$ of degree $D$ in $x$, has a denominator. We show that it divides $s^{D}$, and
that this is sharp (Lemmas~\ref{lem:norm} and~\ref{lem:ideal}). The \emph{$s$-adic cost} $D\log s$ must be paid out of
the decay of $P(x,\Xi_t)$.
\item The conjugate value is $\pm P(1/x,-\Xi_t)$. Here $1/x$ lies inside the unit disc, where the series defining
$\Xi_t$ diverges, so it cannot be estimated analytically. We use a Hankel determinant with $M<K$ poles and a window of
exponents centred so that $P(1/x,-X)=\pm x^{-D}P(x,X)$ (Lemma~\ref{lem:mirror}). The conjugate is then known exactly.
\end{itemize}
The norm inequality becomes $0\le D(\log s-\log x)+2\log|P(x,\Xi_t)|+O(K)$. If $\log|P(x,\Xi_t)|\le(D-\mathrm{ord})\log
x+o(K^3)$ with $D-\mathrm{ord}\le\lambda D$, a contradiction follows as soon as
\[
2\lambda+\frac{\log s}{\log x}<1 .
\]
So everything depends on how small $\lambda$ can be made. At $s=1$ the condition is $\lambda<1/2$; at $s\ge2$ it
needs $\lambda$ well below $1/2$, and the bounds have to be sharp to order $K^3$.

\subsection*{The method}
We use $K$ rows, $M=\mu K$ poles ($\mu\in(2/3,1)$) and the window $[\ell,\ell+2K-2]$ with $\ell=(M-2K+1)/2$. The
polynomial $P$ is $\Delta_{K,M}$ normalised by a product of cyclotomic polynomials. Four quantities enter, each to
order $K^3$. Their coefficients at the parameter $\mu^*=3193/4000$ used in the proof are:
\begin{center}
\small
\begin{tabular}{lll}
\toprule
quantity & $K^3$-coefficient & proved in\\
\midrule
$c_B=\sum_d\varphi(d)B_d\le U$ & $C(\mu^*)=0.4879675$ (of $U$) & Theorems~\ref{thm:B},~\ref{thm:P1}\\
degree at $\infty$, $\dinf$ & $\le\cb(\mu^*)=0.3841609$ & Theorems~\ref{thm:CB},~\ref{thm:P2}\\
order at $\infty$, $\vartheta$ & $\ge\Lambda_\infty(\mu^*)=0.0460357$ & Theorem~\ref{thm:MP}\\
mirror term $KM(M+1)$ & $=\mu^{*2}=0.6372031$ & Corollary~\ref{cor:mirror}\\
\midrule
degree $D$ of $P$ & $\le0.6190862$ & Lemma~\ref{lem:Pt}\\
$D-\mathrm{ord}$ & $\le0.1888896$ & Lemma~\ref{lem:Pt}\\
$\lambda^+=$ ratio of the two & $0.3051103$ & \\
\bottomrule
\end{tabular}
\end{center}
Here $D=c_B+2\dinf-KM(M+1)$ and $D-\mathrm{ord}=c_B+\dinf-KM(M+1)-\vartheta$ (Lemma~\ref{lem:Pt}); the coefficient
of $c_B$ is that of the upper bound $U\ge c_B$ of Theorem~\ref{thm:P1}. Nonvanishing of $\Delta_{K,M(K)}(x;\Xi_t)$ for infinitely many $K$ along the path is Theorem~\ref{thm:N}. The new
ingredients, compared with \cite{KriL,KriB}, are:
\begin{itemize}
\item the mirror identity for the centred window, which makes the normalised determinant reciprocal
(Section~\ref{sec:setup}), and the norm lemma at a non-integral quadratic point (Section~\ref{sec:norm});
\item a nonvanishing theorem for $M<K$, by a two-point Pad\'e argument (Section~\ref{sec:nonvan});
\item exact bounds for the degree and the order at $x=\infty$, by a Cauchy--Binet count and a shift identity for the
moment functional (Section~\ref{sec:yadic});
\item cyclotomic bounds for Laurent windows, including common zeros of all coefficients at roots of unity of even order
(Section~\ref{sec:cyclo}), and their summation with explicit errors (Section~\ref{sec:psum}).
\end{itemize}
The $K^3$-coefficient $C(\mu)$ of the cyclotomic bound is an explicit integral, which we evaluate in ball arithmetic
(Proposition~\ref{prop:constants}).

\subsection*{The threshold}
The criterion is $x_t>s^{1/(1-2\lambda^+(\mu))}$ for some admissible $\mu$ (Theorem~\ref{thm:criterion}). Our bounds
cannot do better than $\lambda^+\ge0.30505$ on $[2/3,1]$ (Remark~\ref{rem:limits}). The resulting boundary is:
\begin{center}
\small
\begin{tabular}{rrrr}
\toprule
$s$ & $f(s)=s^{1+\gamma}+s^{1-\gamma}$ & least $a$ proved & largest $a$ out of reach\\
\midrule
1 & 2.00 & 3 & --\\
2 & 12.18 & 13 & 11\\
3 & 50.44 & 52 & 50\\
4 & 140.29 & 141 & 139\\
5 & 310.69 & 311 & 309\\
6 & 595.09 & 599 & 593\\
7 & 1031.01 & 1032 & 1028\\
8 & 1659.69 & 1661 & 1655\\
9 & 2525.86 & 2527 & 2521\\
10 & 3677.54 & 3679 & 3669\\
\bottomrule
\end{tabular}
\end{center}
The last column lists the largest $a$ prime to $s$ for which the final inequality fails for every $\mu\in[2/3,1]$ with
the bounds of this paper; it is not a statement about $Z_3$. For $s\le5$ no $a$ prime to $s$ lies between the last two columns; for $s=6,\dots,10$ there are $1$, $2$, $2$, $3$, $3$ such $a$. In
particular $t=11/2$, $9/2$, $7/2$ are out of reach (Section~\ref{sec:numerics}).

\subsection*{Organisation}
Section~\ref{sec:setup} defines the determinant and proves the mirror identity and the expansion at $x=\infty$.
Section~\ref{sec:norm} constructs the integer polynomial $\Pt$ and proves the norm inequality. Section~\ref{sec:height}
bounds $|\Pt(\xt,\Xi_t)|$ from above. Section~\ref{sec:nonvan} proves nonvanishing. Sections~\ref{sec:yadic}
and~\ref{sec:cyclo} bound the three quantities $\dinf$, $\vartheta$ and $c_B$, and Section~\ref{sec:psum} sums them.
Section~\ref{sec:assembly} assembles the proof. Section~\ref{sec:numerics} reports numerical checks and controls, and
Section~\ref{sec:open} lists open problems. Only the steps up to Section~\ref{sec:assembly} are part of the proof.

\section{The construction}\label{sec:setup}

\subsection{The series}
Let $t=a/s>2$ in lowest terms, $\Dt=a^2-4s^2$, and $\xt=(a+\sqrt{\Dt})/(2s)$, the root $>1$ of $sx^2-ax+s=0$; its
conjugate root is $1/\xt$. For $x>1$ we have $U_n(x+x^{-1})=(x^n-x^{-n})/(x-x^{-1})$ and
\[
\frac1{(x^N-x^{-N})^3}=\frac{x^{3N}}{(x^{2N}-1)^3}=:\psi_N(x).
\]
Put
\[
X(y)=\sum_{N\ge1}\frac{y^{3N}}{(1-y^{2N})^3}\in\ZZ_{\ge0}[[y]],\qquad \Xi_t=X(1/\xt)=\sum_{N\ge1}\psi_N(\xt).
\]
$X(y)$ has radius of convergence $1$ and $v_y(X)=3$. Then
\begin{equation}\label{eq:Z3}
Z_3(t)=(\xt-\xt^{-1})^3\,\Xi_t,\qquad \xt-\xt^{-1}=\sqrt{\Dt}/s .
\end{equation}

\subsection{The functional and the determinant}
Let $x$ be an indeterminate and $w=x^{-2}$. For $k\in\ZZ$ and $N\ge1$ put
\[
\nu_k=\frac{k(k+1)}{x^{2k+1}-1}\ (\nu_0=\nu_{-1}=0),\qquad \psi_N=\frac{x^{3N}}{(x^{2N}-1)^3},\qquad S_a=\sum_{N\le a}\psi_N .
\]
Fix an odd $M\ge1$, put $D_M(u)=\prod_{a=1}^M(1-w^au)$ (we write $u$ for the variable of the functional), and let
\[
\cV_M=\QQ(x)[u,u^{-1}]\oplus\bigoplus_{a=1}^M\QQ(x)\,(1-w^au)^{-1},
\]
a direct sum by uniqueness of partial fractions. For an indeterminate (or a number) $X$ let
$L_X:\cV_M\to\QQ(x)[X]$ be the $\QQ(x)$-linear map with
\begin{equation}\label{eq:LX}
L_X(u^k)=\nu_k\quad(k\in\ZZ),\qquad L_X\bigl((1-w^au)^{-1}\bigr)=2x^a(X-S_a)\quad(1\le a\le M).
\end{equation}
By partial fractions, $1/D_M=\sum_ac_a(1-w^au)^{-1}$ with $c_a=\prod_{b\ne a}(1-w^{b-a})^{-1}$, and
\begin{equation}\label{eq:pf}
\frac{u^k}{1-w^au}=
\begin{cases}w^{-ak}\Bigl[(1-w^au)^{-1}-\sum_{j<k}(w^au)^j\Bigr],&k\ge0,\\[2pt]
\sum_{j<|k|}w^{aj}u^{j+k}+w^{a|k|}(1-w^au)^{-1},&k<0,\end{cases}
\end{equation}
so $u^k/D_M\in\cV_M$ for all $k$. For $K\ge1$ put
\begin{gather*}
\ell=\ell(K,M)=\frac{M-2K+1}2\in\ZZ,\qquad e_k=L_X(u^k/D_M),\\
\Delta_{K,M}(x;X)=\det\bigl[e_{\ell+i+j}\bigr]_{0\le i,j<K}=\sum_{j=0}^K\delta_j(x)X^j .
\end{gather*}
The window $[\ell,\ell+2K-2]$ is symmetric about $(M-1)/2$. The determinants of \cite{KriL,KriB} have $M=K$ and an
uncentred window. By~\eqref{eq:LX}, every entry has the form $\alpha+\beta X$ with
$\alpha,\beta\in\QQ(x)$; the coefficient of $X$ in $e_k$ is $\sum_a2c_ax^{a(2k+1)}$, by~\eqref{eq:pf}.

\begin{lemma}\label{lem:ring}
The coefficients $\delta_j$ lie in $R:=\ZZ[x,x^{-1},\Phi_d(x)^{-1}:d\ge1]$. No rational constant is inverted.
\end{lemma}

\begin{proof}
$1-w^{n}=x^{-2n}(x^{2n}-1)$ and $x^n-1=\prod_{d\mid n}\Phi_d$, so $c_a$, $\nu_k$ and $\psi_N$ lie in $R$. By~\eqref{eq:pf}
every entry is $\alpha+\beta X$ with $\alpha,\beta\in R$.
\end{proof}

\subsection{The mirror identity}

\begin{lemma}\label{lem:mirror}
For every $K\ge1$ and odd $M\ge1$, in $\QQ(x)[X]$,
\[
\Delta_{K,M}(1/x;-X)=(-1)^{MK}x^{-KM(M+1)}\,\Delta_{K,M}(x;X).
\]
\end{lemma}

\begin{proof}
Write $L^{(x,X)}$ for the functional at base $x$ and parameter $X$.
\emph{Monomials.} $\nu_k(1/x)=k(k+1)/(x^{-(2k+1)}-1)$. With $k'=-1-k$ we have $k'(k'+1)=k(k+1)$ and $2k'+1=-(2k+1)$, so
$\nu_k(1/x)=\nu_{-1-k}(x)$, i.e.\ $L^{(1/x,-X)}(u^k)=L^{(x,X)}(u^{-1}\cdot u^{-k})$.
\emph{Poles.} At base $1/x$ the pole functions are $(1-x^{2a}u)^{-1}$, with value $2x^{-a}(-X-S_a(1/x))$. Since
$\psi_N(1/x)=-\psi_N(x)$, this is $-2x^{-a}(X-S_a(x))$. On the other hand
$u^{-1}(1-x^{2a}/u)^{-1}=(u-x^{2a})^{-1}=-x^{-2a}(1-w^au)^{-1}$, whose value under $L^{(x,X)}$ is
$-2x^{-a}(X-S_a(x))$.
Hence $L^{(1/x,-X)}(h)=L^{(x,X)}(u^{-1}h(1/u))$ for every $h$ in the space $\cV_M$ at base $1/x$. Apply this to
$h=u^k/\prod_a(1-x^{2a}u)$: then $u^{-1}h(1/u)=u^{M-1-k}/\prod_a(u-x^{2a})$, and
$\prod_a(u-x^{2a})=(-1)^Mx^{M(M+1)}D_M(u)$. So the entry of index $k$ at $(1/x,-X)$ is $(-1)^Mx^{-M(M+1)}$ times the
entry of index $M-1-k$ at $(x,X)$. Since $M-1-2\ell=2K-2$, we have $M-1-(\ell+i+j)=\ell+(K-1-i)+(K-1-j)$. So the Hankel
matrix at $(1/x,-X)$ is $(-1)^Mx^{-M(M+1)}$ times the matrix at $(x,X)$ with rows and columns reversed, and the
determinants agree.
\end{proof}

For $f\in\QQ(x)^\times$ let $\ord_0f$ be its order at $x=0$ and $\deg_\infty f=\deg(\text{numerator})-
\deg(\text{denominator})$.

\begin{corollary}\label{cor:mirror}
For every nonzero $\delta_j$, $\ord_0\delta_j+\deg_\infty\delta_j=KM(M+1)$. Hence, if $\Delta_{K,M}\ne0$ and
$m_0:=\min_j\ord_0\delta_j$, $\dinf:=\max_j\deg_\infty\delta_j$ (over the nonzero $\delta_j$), then
\[
m_0+\dinf=KM(M+1),\qquad \dinf\ge KM(M+1)/2\ge m_0 .
\]
\end{corollary}

\begin{proof}
Comparing the coefficients of $X^j$ in Lemma~\ref{lem:mirror} gives $\delta_j(1/x)=\pm x^{-KM(M+1)}\delta_j(x)$, and
$\ord_0f(1/x)=-\deg_\infty f(x)$. Minimising $\ord_0\delta_j$ is maximising $\deg_\infty\delta_j$. Finally
$\dinf\ge\deg_\infty\delta_j\ge\ord_0\delta_j\ge m_0$ for any nonzero $\delta_j$.
\end{proof}

\subsection{The expansion at \texorpdfstring{$x=\infty$}{x = infinity}}\label{sec:step0}
Put $y=1/x$ and embed $\QQ(x)\subset\QQ((y))$; $v$ denotes the $y$-adic valuation. In $y$, for all $k\in\ZZ$,
\begin{equation}\label{eq:nuy}
\nu_k=k(k+1)\frac{z_k}{1-z_k},\qquad z_k=y^{2k+1};
\end{equation}
so $\nu_k=k(k+1)\sum_{n\ge1}y^{n(2k+1)}$ for $k\ge1$ and $\nu_k=-k(k+1)/(1-y^{|2k+1|})$ for $k\le-2$. Thus
$\nu_k\in\ZZ[[y]]$, with $v(\nu_k)=2k+1$ for $k\ge1$ and $v(\nu_k)=0$ for $k\le-2$. Also $\psi_N=y^{3N}/(1-y^{2N})^3$. Let
$h:=1/D_M=\sum_{r\ge0}h_ru^r$, where $h_r\in\ZZ[y]$ is the complete homogeneous symmetric polynomial of degree $r$ in
$y^2,y^4,\dots,y^{2M}$; so $v(h_r)=2r$.

\begin{lemma}\label{lem:step0}
\textup{(a)} For $a\ge1$, $\sum_{k\ge0}y^{2ak}\nu_k=2x^a(X(y)-S_a)$ in $\QQ((y))$.
\textup{(b)} For $k\in\ZZ$ and $1\le a\le M$, $L_{X(y)}\bigl(u^k/(1-w^au)\bigr)=\sum_{r\ge0}y^{2ar}\nu_{k+r}$.
\textup{(c)} $A_k:=L_{X(y)}(u^k/D_M)=\sum_{r\ge0}h_r\nu_{k+r}\in\ZZ[[y]]$.
\textup{(d)} Hence $\Delta_{K,M}(1/y;X(y))=\det[A_{\ell+i+j}]$, and for every Laurent polynomial $f$ over $\ZZ[y]$,
\begin{equation}\label{eq:F}
L_{X(y)}(f/D_M)=\sum_kF_k\nu_k,\qquad F=f\cdot h=\sum_kF_ku^k,\quad F_k\in\ZZ[y].
\end{equation}
\end{lemma}

\begin{proof}
(a) $\sum_ky^{2ak}k(k+1)\sum_{n\ge1}y^{n(2k+1)}=\sum_ny^n\cdot2y^{2(a+n)}/(1-y^{2(a+n)})^3
=2y^{-a}\sum_{N>a}y^{3N}/(1-y^{2N})^3$, using $\sum_kk(k+1)q^k=2q/(1-q)^3$.
(b) For $k\ge0$ apply $L_{X(y)}$ to~\eqref{eq:pf} and use (a): the value is
$w^{-ak}[\sum_{r\ge0}w^{ar}\nu_r-\sum_{j<k}w^{aj}\nu_j]=\sum_{r\ge0}w^{ar}\nu_{k+r}$. For $k<0$ the value is
$\sum_{j<|k|}w^{aj}\nu_{j+k}+w^{a|k|}\sum_{r\ge0}w^{ar}\nu_r$, the same series. It converges since $v(\nu_m)\ge0$.
(c) $A_k=\sum_ac_a\sum_rw^{ar}\nu_{k+r}$ and $\sum_ac_aw^{ar}=h_r$.
(d) $L_X$ is affine in $X$, so substituting $X=X(y)$ in the entries gives $A_{\ell+i+j}$; \eqref{eq:F} follows by
linearity.
\end{proof}

\subsection{Three invariants}\label{sec:invariants}
Assume $\Delta_{K,M}\ne0$. Besides $m_0$ and $\dinf$ we use:
\begin{itemize}
\item $n_d:=-\min_jv_{\Phi_d}(\delta_j)$ for $d\ge1$, where $v_{\Phi_d}$ is the $\Phi_d(x)$-adic valuation. By
Lemma~\ref{lem:ring}, $n_d\le0$ for all but finitely many $d$. A negative $n_d$ means that $\Phi_d$ divides every
$\delta_j$.
\item $\vartheta:=v\bigl(\Delta_{K,M}(1/y;X(y))\bigr)$, the order at $y=0$ of the Laurent series obtained by
substituting $x=1/y$ and the series $X(y)$ into $\Delta_{K,M}$.
\end{itemize}

\section{The integer polynomial and the norm inequality}\label{sec:norm}

\begin{lemma}\label{lem:Pt}
Assume $\Delta=\Delta_{K,M}\ne0$, and let $(B_d)_{d\ge1}$ be integers, all but finitely many zero, with $B_d\ge n_d$ for
every $d$. Put $c_B=\sum_d\varphi(d)B_d$ and
\[
\Pt(x,X)=x^{-m_0}\prod_d\Phi_d(x)^{B_d}\,\Delta(x;X).
\]
\begin{enumerate}
\item $\Pt\in\ZZ[x][X]$, $\deg_X\Pt\le K$, and $\deg_x\Pt=\Dtil:=c_B+\dinf-m_0=c_B+2\dinf-KM(M+1)$.
\item $\Pt(1/x,-X)=\pm x^{-\Dtil}\,\Pt(x,X)$.
\item $F(y):=y^{\Dtil}\Pt(1/y,X(y))\in\ZZ[[y]]$ has $v(F)=\dinf+\vartheta=:\mathrm{ord}\ge0$. Hence
$\Dtil-\mathrm{ord}=c_B-m_0-\vartheta$.
\item For real $x_0>1$ and any $X_0$: $\Pt(x_0,X_0)\ne0\iff\Delta(x_0;X_0)\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Each $g_j:=x^{-m_0}\prod_d\Phi_d^{B_d}\delta_j$ lies in $R$ (Lemma~\ref{lem:ring}), has no pole at $0$ (choice of
$m_0$) and none at a root of unity ($B_d\ge n_d$). Write $\delta_j=h/(x^c\prod_d\Phi_d^{e_d})$ with $h\in\ZZ[x]$. Then
$g_j=h\cdot g/g'$ with $g,g'\in\ZZ[x]$ monic, and since $g_j\in\QQ[x]$, $g'$ divides $hg$ in $\QQ[x]$, hence in
$\ZZ[x]$ (division by a monic polynomial). So $g_j\in\ZZ[x]$. Its degree is $-m_0+c_B+\deg_\infty\delta_j$; the maximum
over $j$ is $\Dtil$, and the second form of $\Dtil$ is Corollary~\ref{cor:mirror}.
(2) $\Phi_d(1/x)=x^{-\varphi(d)}\Phi_d(x)$ for $d\ge2$ and $\Phi_1(1/x)=-x^{-1}\Phi_1(x)$. With
Lemma~\ref{lem:mirror}, $\Pt(1/x,-X)=\pm x^{m_0-c_B-KM(M+1)}\prod_d\Phi_d^{B_d}\Delta=\pm x^{2m_0-c_B-KM(M+1)}\Pt$, and
$2m_0-c_B-KM(M+1)=m_0-\dinf-c_B=-\Dtil$.
(3) $F\in\ZZ[[y]]$ because $\Pt$ has degree $\Dtil$ in $x$ and $X(y)\in\ZZ[[y]]$. Since $\Phi_d(1/y)=\pm
y^{-\varphi(d)}\Phi_d(y)$ and $\Phi_d(0)=\pm1$, $v(F)=\Dtil+m_0-c_B+\vartheta=\dinf+\vartheta$.
(4) $x^{-m_0}\prod\Phi_d^{B_d}$ is finite and nonzero at $x_0$, which is neither $0$ nor a root of unity.
\end{proof}

No primitivity is assumed: any further common factor of the $\delta_j$ simply stays in $\Pt$.

\begin{lemma}[Norm inequality]\label{lem:norm}
Let $t=a/s>2$ in lowest terms with $\Dt$ not a square, $F=\QQ(\sqrt{\Dt})$, and $\Xi=\varrho\sqrt{\Dt}$ with
$\varrho\in\QQ$, $\kappa_0=\den(\varrho)$. Let $P\in\ZZ[x][X]$ with $\deg_xP\le N$, $\deg_XP\le K$ and
$P(1/x,-X)=\pm x^{-N}P(x,X)$. If $P(\xt,\Xi)\ne0$, then
\[
0\le N(\log s-\log\xt)+2\log|P(\xt,\Xi)|+2K\log\kappa_0 .
\]
\end{lemma}

\begin{proof}
Let $\sigma$ be the nontrivial automorphism of $F$; $\sigma(\xt)=x_t':=(a-\sqrt{\Dt})/(2s)=1/\xt$ and $\sigma(\Xi)=-\Xi$.
The numbers $s\xt$ and $sx_t'$ are roots of $y^2-ay+s^2$, so they lie in $\cO_F$; and $\kappa_0\Xi=(\kappa_0\varrho)\sqrt
{\Dt}\in\ZZ[\sqrt{\Dt}]\subseteq\cO_F$. Put $\alpha=\kappa_0^KP(\xt,\Xi)\ne0$ and write $P=\sum p_{ij}x^iX^j$. Then
\[
s^N\Nm(\alpha)=s^N\alpha\,\sigma(\alpha)=\sum_{i,j,k,l}p_{ij}p_{kl}\,\bigl[\kappa_0^{K-j}(\kappa_0\Xi)^j\bigr]
\bigl[\kappa_0^{K-l}(-\kappa_0\Xi)^l\bigr]\,s^N\xt^{\,i-k},
\]
and for $n=i-k$ (so $|n|\le N$), $s^N\xt^n=s^{N-n}(s\xt)^n$ if $n\ge0$ and $s^{N-|n|}(sx_t')^{|n|}$ if $n<0$. Hence
$s^N\Nm(\alpha)\in\cO_F\cap\QQ=\ZZ$, and it is nonzero, so $|\Nm(\alpha)|\ge s^{-N}$. Finally
$\sigma(\alpha)=\kappa_0^KP(1/\xt,-\Xi)=\pm\kappa_0^K\xt^{-N}P(\xt,\Xi)$, so
$|\Nm(\alpha)|=\kappa_0^{2K}\xt^{-N}P(\xt,\Xi)^2$.
\end{proof}

The proof uses only $s\xt,sx_t'\in\cO_F$ and $\xt x_t'=1$. The next lemma explains why the cost is $N\log s$ and not
$2N\log s$, which the cruder observation $s^NP(\xt,\Xi)\kappa_0^K\in\cO_F$ would give.

\begin{lemma}[The denominator ideal]\label{lem:ideal}
In the setting of Lemma~\ref{lem:norm} let $\fa=(s,s\xt)$ and $\fa'=\sigma(\fa)=(s,sx_t')$. Then $\fa+\fa'=\cO_F$,
$\fa\fa'=(s)$, $(\xt)=\fa\fa'^{-1}$, $(s\xt)=\fa^2$ and $\Nm\fa=s$. Every prime dividing $s$ splits in $F$, and no
prime ideal outside $s$ divides $(s\xt)$.
\end{lemma}

\begin{proof}
$\fa+\fa'\ni s\xt+sx_t'=a$ and $\ni s$; since $\gcd(a,s)=1$, $\fa+\fa'=\cO_F$. Next
$\fa\fa'=(s^2,s^2x_t',s^2\xt,s^2)=s(s,s\xt,sx_t')=(s)$. Then $\xt\fa'=(s\xt,s\xt x_t')=(s\xt,s)=\fa$, so
$(\xt)=\fa\fa'^{-1}$ and $(s\xt)=(s)\fa\fa'^{-1}=\fa^2$. Conjugate ideals have equal norms and $\Nm\fa\Nm\fa'=s^2$, so
$\Nm\fa=s$. If $p\mid s$, some prime $\mathfrak p\mid p$ divides $\fa$; as $\mathfrak p\nmid\fa'$, $\sigma\mathfrak
p\ne\mathfrak p$, so $p$ splits. Finally $(s\xt)(sx_t')=(s^2)$, so every prime dividing $(s\xt)$ lies over a prime
dividing $s$.
\end{proof}

So the denominator of $\xt^i$ is the ideal $\fa'^i$, of norm $s^i$, and not the principal ideal $(s)^i$, of norm $s^{2i}$.
The bound of Lemma~\ref{lem:norm} is attained: for $a=2s+1$ with $\Dt=4s+1$ not a square (e.g.\ $s=3$; for $s=2$ one gets the rational $x_{5/2}=2$) and $P=(x-1)^N$ one has $\Nm(\xt-1)=2-a/s=-1/s$. Whether
$\fa$ is principal plays no role; for $t=11/2$, $\fa$ is not principal in $\QQ(\sqrt{105})$, whose class number is $2$.

\section{Height and tail}\label{sec:height}

\begin{lemma}[Tail]\label{lem:tail}
Let $G\in\CC[x,X]$ with $\deg_xG\le N_G$, $\deg_XG\le K$ and coefficients of modulus $\le H_G$. Put
$F_G(y)=y^{N_G}G(1/y,X(y))\in\CC[[y]]$ and $o=v(F_G)$. For $0<r<1$ and real $x>1/r$,
\begin{multline*}
\log|G(x,X(1/x))|\le(N_G-o)\log x+\log H_G+\log\frac1{1-r}\\
+\log\sum_{j\le K}X(r)^j+o\log\frac1r+\log\frac1{1-1/(xr)} .
\end{multline*}
\end{lemma}

\begin{proof}
Write $F_G=\sum_jG_j^*(y)X(y)^j$ with $G_j^*(y)=y^{N_G}G_j(1/y)$. On $|y|=r$, $|G_j^*|\le H_G/(1-r)$ and
$|X(y)|\le X(r)$ (nonnegative coefficients), so $\max_{|y|=r}|F_G|=:M_r\le H_G(1-r)^{-1}\sum_jX(r)^j$. By Cauchy's
estimate $|[y^n]F_G|\le M_rr^{-n}$, so for $y_0=1/x<r$, $|F_G(y_0)|\le M_r(y_0/r)^o/(1-y_0/r)$. Finally
$G(x,X(1/x))=x^{N_G}F_G(1/x)$.
\end{proof}

\begin{lemma}\label{lem:Xr}
For $K\ge2$, $X(1-1/K)\le\tfrac12\zeta(3)K^3+4K$.
\end{lemma}

\begin{proof}
With $r=1-1/K$, $1-r^{2N}\ge1-e^{-2N/K}\ge(2N/K)/(1+2N/K)$, so $(1-r^{2N})^{-3}\le(1+K/2N)^3\le4(1+(K/2N)^3)$. Sum
against $r^{3N}\le1$ for the cubic term and use $\sum_Nr^{3N}\le K$ for the constant term.
\end{proof}

\begin{lemma}[Torus bound]\label{lem:torus}
Let $M\le K$ and $\rho=1+1/K$. Then $\log\max\{|\Delta_{K,M}(x;X)|:|x|=\rho,\ |X|=1\}\le KM\log(K+1)+O(K^2)$, with an
absolute implied constant.
\end{lemma}

\begin{proof}
On $|x|=\rho$ and $n\ge1$: $|x^n-1|\ge\rho^n-1\ge1/K$ and $|1-x^{-n}|\ge1-\rho^{-1}=1/(K+1)$. Hence
$|c_a|\le(K+1)^{M-1}$ (for $b<a$ write $1-x^{2(a-b)}=x^{2(a-b)}(x^{-2(a-b)}-1)$), $|\nu_k|\le k(k+1)(K+1)$,
$|\psi_N|=|x^N-x^{-N}|^{-3}\le(\rho-\rho^{-1})^{-3}\le K^3$ and $|S_a|\le MK^3$. The indices in the window satisfy
$|k|\le2K$, so $|w^{-ak}|\le\rho^{4MK}\le e^{4M}$ and $|w^{aj}|\le1$ for $j\ge0$. By~\eqref{eq:pf}, every
$L_X(u^k/(1-w^au))$ with $|X|=1$ has modulus at most $e^{4M}\bigl(2e(1+MK^3)+\sum_{|j|\le2K}|\nu_j|\bigr)=e^{O(K)}$. So
every entry $e_k=\sum_ac_aL_X(u^k/(1-w^au))$ has $\log|e_k|\le M\log(K+1)+O(K)$, and Hadamard's inequality gives the
claim.
\end{proof}

\begin{lemma}[Height]\label{lem:height}
In the setting of Lemma~\ref{lem:Pt} with $M\le K$, the coefficients of $\Pt$ have modulus at most $e^{\mathcal H}$,
\begin{gather*}
\mathcal H=\frac{|m_0|}K+\sum_d|B_d|\beta_d+\log\max_{|x|=\rho,|X|=1}|\Delta_{K,M}|,\\
\beta_d=\frac{\varphi(d)}K+2^{\omega(d)-1}\log(2K+2)\ (d\ge2),\qquad\beta_1=\log(K+2),
\end{gather*}
where $\rho=1+1/K$ and $\omega(d)$ is the number of prime factors of $d$.
\end{lemma}

\begin{proof}
By Cauchy's estimate on the torus $|x|=\rho\ge1$, $|X|=1$, every coefficient of $\Pt$ is at most $\max|\Pt|$ there.
$|x^{-m_0}|\le e^{|m_0|/K}$. On $|x|=\rho$, $\log|\Phi_d(x)|=\varphi(d)\log|x|+\sum_{h\mid d}\mu(d/h)\log|1-x^{-h}|$ with
$1/(K+1)\le|1-x^{-h}|\le2$; for $d\ge2$, $2^{\omega(d)-1}$ divisors have $\mu(d/h)=1$ and as many have $\mu(d/h)=-1$,
so $|\log|\Phi_d(x)||\le\beta_d$. For $d=1$, $1/K\le|x-1|\le3$. This bounds the factors $\Phi_d^{B_d}$ of either sign.
\end{proof}

\begin{theorem}[Tail bound for $\Pt$]\label{thm:tailPt}
In the setting of Lemma~\ref{lem:Pt}, let $K\ge2$ and let $x$ be real with $x\ge2K/(K-1)$. Then
\begin{gather*}
\log|\Pt(x,X(1/x))|\le(\Dtil-\mathrm{ord})\log x+\frac{\mathrm{ord}}{K-1}+E',\\
E'=\log H(\Pt)+\log K+K\log\bigl(1+X(1-1/K)\bigr)+\log2,
\end{gather*}
where $H(\Pt)$ is the largest modulus of a coefficient of $\Pt$.
\end{theorem}

\begin{proof}
Lemma~\ref{lem:tail} with $G=\Pt$, $N_G=\Dtil$, $o=\mathrm{ord}$ (Lemma~\ref{lem:Pt}(3)) and $r=1-1/K$:
$\log\frac1{1-r}=\log K$; $\sum_{j\le K}X(r)^j\le(1+X(r))^K$; $\log\frac1r\le\frac1{K-1}$ and $\mathrm{ord}\ge0$;
and $1/(xr)\le1/2$ because $x\ge2K/(K-1)$.
\end{proof}

No upper bound on $\mathrm{ord}$ is used: the term $\mathrm{ord}/(K-1)$ is kept and absorbed in
Section~\ref{sec:assembly}. Only the last term of $E'$ depends on $x$.

\section{Nonvanishing}\label{sec:nonvan}

Throughout this section $x>1$ is a fixed real number, $X_0=X(1/x)=\sum_N\psi_N(x)$, and $x_a=x^{2a}$, so that
$D_M(x_a)=0$ for $1\le a\le M$. Call $(K,M)$ and $(K',M')$ \emph{adjacent} if $(K'-K,M'-M)\in\{\pm(1,0),\pm(1,2)\}$,
and let $\cZ=\{(K,M):M\text{ odd}\ge1,\ \Delta_{K,M}(x;X_0)=0\}$.

\begin{namedthm}{N}\label{thm:N}
On every connected component of $\cZ$ (for the adjacency above), $K-M$ is bounded above.
\end{namedthm}

\begin{corollary}\label{cor:N}
Let $M(K)$ be odd with $M(K+1)-M(K)\in\{0,2\}$ for all large $K$ and $K-M(K)\to\infty$. Then
$\Delta_{K,M(K)}(x;X_0)\ne0$ for infinitely many $K$.
\end{corollary}

\begin{proof}
Otherwise a tail of the path lies in $\cZ$; consecutive points are adjacent, so the tail lies in one component, on
which $K-M$ is unbounded.
\end{proof}

\subsection{The functional as a contour integral}
Let $\sigma_n=x^{-2n}$ ($n\in\ZZ$) and
\[
\Psi(u)=\sum_{n\in\ZZ}x^{-n}\frac{2\sigma_nu^2}{(u-\sigma_n)^3}.
\]
The terms are $O(x^{-3n}/|u|)$ as $n\to+\infty$ and $O(x^{-3|n|}|u|^2)$ as $n\to-\infty$, so $\Psi$ is meromorphic on
$\CC^\times$ with a triple pole at every $\sigma_n$.

\begin{lemma}\label{lem:contour}
For every $r\in(x^{-2},1)$ and every $h\in\cV_M$, $L_{X_0}(h)=\frac1{2\pi i}\oint_{|u|=r}h(u)\Psi(u)\frac{du}u$.
\end{lemma}

\begin{proof}
No $\sigma_n$ lies on the annulus $x^{-2}<|u|<1$. For $n\ge1$ we have $|\sigma_n/u|\le x^{-2}/r<1$ on $|u|=r$, and
$2\sigma u^2/(u-\sigma)^3=\sum_{k\ge1}k(k+1)(\sigma/u)^k$; for $n=-m\le0$ we have $|u/\sigma_n|\le r<1$ and
$2\sigma u^2/(u-\sigma)^3=-\sum_{j\ge2}j(j-1)(u/\sigma)^j$. Both double series converge absolutely and uniformly on
$|u|=r$. Collecting, the coefficient of $u^{-k}$ is $k(k+1)\sum_{n\ge1}x^{-n(2k+1)}=\nu_k$ for $k\ge0$, and
$-k(k+1)\sum_{m\ge0}x^{m(2k+1)}=\nu_k$ for $k\le-1$. So $\Psi(u)=\sum_k\nu_ku^{-k}$ on $|u|=r$, which gives the claim for
$h=u^k$. For $h=(1-cu)^{-1}$ with $c=w^a$, expand $h=\sum_jc^ju^j$ uniformly on $|u|=r$: the integral is
$\sum_jc^j\nu_j=\sum_{n\ge1}x^{-n}\,2cx^{-2n}/(1-cx^{-2n})^3=2x^a\sum_{N>a}\psi_N=2x^a(X_0-S_a)$.
\end{proof}

For $|z|\ne r$ put $\cF(z)=\frac1{2\pi i}\oint_{|u|=r}\Psi(u)(z-u)^{-1}\frac{du}u$. Expanding $(z-u)^{-1}$,
\begin{align*}
\cF_{\rm out}(z)&=\sum_{k\ge0}\nu_kz^{-k-1}=\sum_{n\ge1}x^{-n}\frac{2\sigma_nz}{(z-\sigma_n)^3}&&(|z|>r),\\
\cF_{\rm in}(z)&=-\sum_{k\ge0}\nu_{-k-1}z^k=-\sum_{n\le0}x^{-n}\frac{2\sigma_nz}{(z-\sigma_n)^3}&&(|z|<r).
\end{align*}

\begin{lemma}\label{lem:irrational}
Neither $\cF_{\rm out}$ nor $\cF_{\rm in}$ is the restriction of a rational function.
\end{lemma}

\begin{proof}
The closed form continues $\cF_{\rm out}$ meromorphically to $\CC^\times$; near $\sigma_n$ ($n\ge1$) only the $n$-th term is
singular, with a triple pole of leading coefficient $2x^{-n}\sigma_n^2\ne0$. The $\sigma_n$ are distinct, so there are
infinitely many poles in the connected domain $\CC^\times$, which a rational function cannot have (identity theorem).
Likewise $\cF_{\rm in}$ continues to $\CC$ with triple poles at $\sigma_n$, $n\le0$.
\end{proof}

\subsection{A two-point Pad\'e form}
For a nonzero Laurent series $E$ in $z^{-1}$ (resp.\ in $z$) let $\topx E$ (resp.\ $\botx E$) be its largest (resp.\
smallest) exponent; for a Laurent polynomial both are defined.

\begin{lemma}\label{lem:pade}
Let $(K,M)\in\cZ$ and let $(q_j)_{j<K}\ne0$ be a kernel vector of $[e_{\ell+i+j}]$ at $X=X_0$. Put
$P(u)=u^\ell\sum_jq_ju^j$, so that $\botx P\ge\ell$, $\topx P\le(M-1)/2$, and $L_{X_0}(u^iP/D_M)=0$ for $0\le i<K$.
There is a Laurent polynomial $\Pi$ such that $E_{\rm out}:=P\cF_{\rm out}-\Pi$ and $E_{\rm in}:=P\cF_{\rm in}-\Pi$
satisfy
\[
\topx E_{\rm out}\le M-K-1,\qquad E_{\rm out}(x_a)=0\ (1\le a\le M),\qquad \botx E_{\rm in}\ge0 .
\]
\end{lemma}

\begin{proof}
Put $D=D_M$ and $R(z)=\frac1{2\pi i}\oint_{|u|=r}P(u)\Psi(u)D(u)^{-1}(z-u)^{-1}\frac{du}u$. The Laurent polynomial
$P(z)D(u)-P(u)D(z)$ vanishes on $z=u$, so it equals $(z-u)\sum_jz^jc_j(u)$ with Laurent polynomials $c_j$; put
$\Pi(z)=\sum_jz^jL_{X_0}(c_j/D)$ (here $c_j/D\in\cV_M$). From
$\frac{P(u)D(z)}{D(u)(z-u)}=\frac{P(z)}{z-u}-\sum_jz^j\frac{c_j(u)}{D(u)}$ and Lemma~\ref{lem:contour} we get
$P\cF-\Pi=D\cdot R$ on both components of $\{|z|\ne r\}$. For $|z|>r$,
$R(z)=\sum_{i\ge0}z^{-i-1}L_{X_0}(u^iP/D)=O(z^{-K-1})$, and $D$ has degree $M$; also $R$ is analytic at
$x_a>1>r$, where $D$ vanishes. For $|z|<r$, $R(z)=-\sum_{i\ge0}z^iL_{X_0}(u^{-i-1}P/D)$ is analytic at $0$.
\end{proof}

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:N}}{Proof of Theorem N}}

\begin{lemma}\label{lem:adjacent}
If $(K_1,M_1),(K_2,M_2)\in\cZ$ are adjacent, with data $P_i,\Pi_i$ from Lemma~\ref{lem:pade}, then
$\Pi_1/P_1=\Pi_2/P_2$.
\end{lemma}

\begin{proof}
$V=\Pi_2P_1-\Pi_1P_2$ is a Laurent polynomial, equal to $P_2E_1-P_1E_2$ on each component. Put
$\ell_i=(M_i+1)/2-K_i$, so $M_i-K_i-1=\ell_i+(M_i-3)/2$. The outer expansions give
$\topx V\le(M_1+M_2)/2-2+\max(\ell_1,\ell_2)$, the inner ones $\botx V\ge\min(\ell_1,\ell_2)$, and $V(x_a)=0$ for
$a\le\min(M_1,M_2)$. For the step $(1,0)$, $\ell$ drops by one and the span $\topx V-\botx V$ is at most $M-1$; for the
step $(1,2)$, $\ell$ is unchanged and the span is at most $M_1-1=\min(M_1,M_2)-1$. In both cases $z^{-\botx V}V$ is a
polynomial of degree less than the number of its distinct roots $x_a$, so $V=0$.
\end{proof}

The step $(0,2)$ would give span $M$ with $M$ zeros, one short; this is why it is not an adjacency.

\begin{proof}[Proof of Theorem~\ref{thm:N}]
By Lemma~\ref{lem:adjacent}, all members of a component $\mathcal C$ have the same quotient $\Pi/P=G_1/G_2$, with
$G_1,G_2$ coprime in the principal ideal domain $\CC[z^{\pm1}]$. For each member, $PG_1=\Pi G_2$, so $G_2\mid P$; put
$W=P/G_2\ne0$, so $\Pi=WG_1$ and $E_{\rm out/in}=W\cdot(G_2\cF_{\rm out/in}-G_1)$. By Lemma~\ref{lem:irrational},
$G_2\cF_{\rm out}-G_1$ and $G_2\cF_{\rm in}-G_1$ are not zero; let $p_\infty$ be the top exponent of the first (at
$\infty$) and $p_0$ the bottom exponent of the second (at $0$). They depend only on $\mathcal C$. By
Lemma~\ref{lem:pade}, $\topx W\le M-K-1-p_\infty$ and $\botx W\ge-p_0$. As $W\ne0$, $K-M\le p_0-p_\infty-1$.
\end{proof}

\begin{remark}\label{rem:Nall}
The value $X_0$ plays no special role. If $\Pi^X$ is built with $L_X$, the identity $P\cF-\Pi^X=D\cdot R^X$ holds
coefficientwise for formal expansions at $\infty$ and at $0$, and $E^X_{\rm out}(x_a)=-(X-X_0)\,2x^{-a}P(x_a)$, the same
multiple of $P(x_a)$ for every $(K,M)$; so $V(x_a)=0$ in Lemma~\ref{lem:adjacent} still holds, and Theorem~\ref{thm:N}
holds for every $X\in\CC$. The irrationality argument uses the smallness of $\Delta$ at $X_0$, not its nonvanishing.
Without the infinitely many poles of $\cF$ the theorem fails: with finitely many atoms $\sigma_1,\dots,\sigma_J$ in
place of $\Psi$, all determinants with $K>3J$ vanish (Section~\ref{sec:numerics}).
\end{remark}

\section{The degree and the order at \texorpdfstring{$x=\infty$}{x = infinity}}\label{sec:yadic}

We work in $\QQ((y))$, $y=1/x$, as in Section~\ref{sec:step0}.

\subsection{The degree}
For $0\le j\le\min(K,M)$ put
\[
\CB_j(K,M)=\max_{1\le a_1<\dots<a_j\le M}\ \sum_{l=1}^j\bigl(-a_l^2+c_la_l\bigr),\qquad c_l=M+2K-1-4(j-l),
\]
and $\CB(K,M)=\max_j\CB_j(K,M)$.

\begin{theorem}\label{thm:CB}
For $K\ge1$ and odd $M\le2K-1$ with $\Delta_{K,M}\ne0$, $\dinf\le\CB(K,M)$.
\end{theorem}

\begin{proof}
By~\eqref{eq:pf} the entries are $T_k=A_k+ZY_k$ with $Z=X-X(y)$, $A_k\in\ZZ[[y]]$ (Lemma~\ref{lem:step0}) and
$Y_k=\sum_a2c_ax^{a(2k+1)}$. So $Y=[Y_{\ell+i+j}]=V\operatorname{diag}(\beta)V^{T}$ with $V_{ia}=x^{2ai}$ ($K\times M$) and
$\beta_a=2c_ax^{a(2\ell+1)}$. For $b<a$, $1-w^{b-a}=-y^{-2(a-b)}(1-y^{2(a-b)})$, while for $b>a$ it is a unit; so
$v(c_a)=\sum_{b<a}2(a-b)=a(a-1)$ and $v(\beta_a)=a^2-a(2\ell+2)=a^2-a(M-2K+3)$. By multilinearity and Cauchy--Binet,
\begin{multline*}
\det(A+ZY)\\=\sum_jZ^j\!\!\sum_{|I|=|J|=j}\!\!\pm\det A[I^c,J^c]\sum_{|S|=j}\det V[I,S]\Bigl(\prod_{a\in S}\beta_a\Bigr)
\det V[J,S].
\end{multline*}
For $S=\{a_1<\dots<a_j\}$ and $I=\{i_1<\dots<i_j\}$ (so $i_l\le K-j+l-1$), every term of $\det V[I,S]$ has valuation
$\ge-2\sum_la_li_l\ge-2\sum_la_l(K-j+l-1)$, by the rearrangement inequality; likewise for $J$. With $v(\det A[\cdot])\ge0$,
every term of the $Z^j$-coefficient $\hat c_j$ has valuation
$\ge\sum_l[a_l^2-a_l(M-2K+3)-4a_l(K-j+l-1)]=-\sum_l(-a_l^2+c_la_l)$, so $-v(\hat c_j)\le\CB_j$. Finally
$\delta_i(1/y)=\sum_{j\ge i}\hat c_j\binom ji(-X(y))^{j-i}$ and $v(X(y))=3$, so $\deg_\infty\delta_i=-v(\delta_i(1/y))\le\CB$.
\end{proof}

\subsection{The order}
Let $\cL$ be the ring of Laurent series $F=\sum_{k\ge k_0}F_ku^k$ with $F_k\in\QQ((y))$ and $v(F_k)$ bounded below. Put
$\sigma_m=y^{2m}$ ($m\in\ZZ$). For $m\ge1$ the evaluation $F(\sigma_m)=\sum_kF_ky^{2mk}$ converges and is a ring
homomorphism. Let $\theta=u\,d/du$, $\Theta=\theta(\theta+1)$, and $L(F):=\sum_kF_k\nu_k$, which converges since
$v(\nu_k)=2k+1$ for $k\ge1$. By~\eqref{eq:F}, $L(f\cdot h)=L_{X(y)}(f/D_M)$. Put $\Gm_m(F)=\min_k(v(F_k)+2mk)$.

\begin{lemma}\label{lem:ABC}
Let $F\in\cL$ and $N\ge0$, and put $F^{[N]}(u)=y^NF(y^{2N}u)$.
\begin{enumerate}
\item[(A)] $L(F)=\sum_{m=1}^Ny^m(\Theta F)(\sigma_m)+L(F^{[N]})$.
\item[(B)] $v(L(F^{[N]}))\ge\min\bigl(\min_{k\le-2}[v(F_k)+N(2k+1)],\,\min_{k\ge1}[v(F_k)+(N+1)(2k+1)]\bigr)\ge N+\Gm_N(F)$;
if $F_k=0$ for all $k\le-2$, then $v(L(F^{[N]}))\ge(N+1)+\Gm_{N+1}(F)$.
\item[(C)] If $F=(u-\sigma_m)^3H$ with $H\in\cL$ and $m\ge1$, then $(\Theta F)(\sigma_m)=0$. $\Gm_m$ is superadditive,
and for $m\ge0$: $\Gm_m(u^c)=2mc$, $\Gm_m(1-\sigma_{m'}u)=0$ $(m'\ge0)$, $\Gm_m(u-\sigma_{m'})=2\min(m,m')$, $\Gm_m(h)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(A) For $F=u^k$ the claim is $\nu_k-z_k^N\nu_k=k(k+1)\sum_{m=1}^Nz_k^m$ with $z_k=y^{2k+1}$, which follows
from~\eqref{eq:nuy} and $z(1-z^N)/(1-z)=\sum_{m\le N}z^m$; this is valid for every $k\in\ZZ$. In general all sums
converge $y$-adically, and the finite $m$-sum commutes with the $k$-sum.
(B) $F^{[N]}_k=y^{N(2k+1)}F_k$, and $v(\nu_k)=0$ for $k\le-2$, $=2k+1$ for $k\ge1$, $\nu_0=\nu_{-1}=0$.
(C) $\theta$ maps $(u-\sigma)^3\cL$ into $(u-\sigma)^2\cL$, so $\Theta F\in(u-\sigma_m)\cL$, which evaluation at
$\sigma_m$ kills. The rest is immediate from the definition.
\end{proof}

Let $\ell'=\lfloor\ell/2\rfloor$, $\varepsilon=\ell-2\ell'\in\{0,1\}$, $n_-=-\ell'$, $n_+=K-n_-$ and $\bar n=n_+-n_-$.
For $K\ge2$ and odd $M\le2K-3$ we have $\ell\le-1$, $n_-=\lceil(2K-M-1)/4\rceil\ge1$ and $\bar n\in\{(M\pm1)/2\}$, so
$\bar n\ge0$. Consider the basis of $\mathrm{span}\{u^c:\ell'\le c<\ell'+K\}$ given by
\begin{align*}
b^-_i&=u^{-1-i}\prod_{t<i}(1-\sigma_{\lfloor t/3\rfloor}u)&&(0\le i<n_-),\\
b^+_j&=\prod_{t<j}(u-\sigma_{1+\lfloor t/3\rfloor})&&(0\le j<n_+).
\end{align*}
The transition matrix is block diagonal with unitriangular blocks over $\ZZ[y]$, so
$\Delta_{K,M}(1/y;X(y))=\det G$ with $G_{bb'}=L_{X(y)}(u^\varepsilon bb'/D_M)$. For the mixed entries
$G_{\rm mp}(i,j)=L(F_{ij})$ with $F_{ij}=u^{\varepsilon-1-i}\prod_{t<i}(1-\sigma_{\lfloor t/3\rfloor}u)\,b^+_jh$.

\begin{lemma}\label{lem:entry}
Write $j=3q+\rho$ with $0\le\rho\le2$, and $\Gamma(N)=N(2(j-i)+2+2\varepsilon-3N)$. Then $v(G_{\rm mp}(i,j))\ge0$, and
\[
v(G_{\rm mp}(i,j))\ge\begin{cases}(q+1)(3q+2\rho+2\varepsilon-1),&i=0,\ j\ge1,\\ 3,&(i,j)=(1,2),\\
\max_{0\le N\le q}\Gamma(N)&\text{always.}\end{cases}
\]
\end{lemma}

\begin{proof}
$v\ge0$ holds by Lemma~\ref{lem:step0}. $b^+_j$ contains $(u-\sigma_m)^3$ for $1\le m\le q$ (from $t=3m-3,3m-2,3m-1$). For
$N\le q$, (A) and (C) give $G_{\rm mp}=L(F^{[N]}_{ij})$, and (B), (C) give
$v\ge N+2N(\varepsilon-1-i)+\sum_{t<j}2\min(N,1+\lfloor t/3\rfloor)$. For $N\le q$ the last sum is
$3N(N+1)+2N(j-3N)$, and the total is $\Gamma(N)$. For $i=0$ there are no terms with $k\le-2$; the second form of (B) at
$N=q$ gives $v\ge(q+1)+2(q+1)(\varepsilon-1)+\sum_{t<j}2(1+\lfloor t/3\rfloor)$, and the sum is $(q+1)(3q+2\rho)$. For
$(i,j)=(1,2)$, $F=u^{\varepsilon-2}(1-u)(u-y^2)^2h$; in (B) with $N=0$ the terms $k\ge1$ give $\ge3$ and the only possible
term $k\le-2$ is $F_{-2}=y^4$ (when $\varepsilon=0$).
\end{proof}

\begin{lemma}[Lemma MP]\label{lem:MP}
For $K\ge2$, odd $1\le M\le2K-3$, $0\le i<n_-$, $0\le j<n_+$:
$v(G_{\rm mp}(i,j))\ge\chi_-(i)+\chi_+(j)$, where $\chi_-(i)=-\frac23i\bar n$ and
$\chi_+(j)=\frac{j^2}3-\frac{(j-\bar n)_+^2}3$.
\end{lemma}

\begin{proof}
Write $\chi=\chi_-(i)+\chi_+(j)$. If $j\ge i$ then $\chi\le(j-i)^2/3$: for $j\le\bar n$ the difference is
$i(i+2(\bar n-j))/3\ge0$, for $j\ge\bar n$ it is $((j-i)-\bar n)^2/3$. If $j\le i$ then $\chi\le0\le v$, since $\chi_+(j)\le2j\bar n/3\le2i\bar n/3$. For $i=0$,
$j\ge1$: $(q+1)(3q+2\rho+2\varepsilon-1)-j^2/3\ge2q+2\rho-1-\rho^2/3>0$. For $i\ge1$, $j>i$, $(i,j)\ne(1,2)$: with
$a_0=2(j-i)+2+2\varepsilon$ we have $\Gamma(N)=a_0^2/12-3(N-a_0/6)^2$; let $N_0$ be the integer nearest $a_0/6$. If
$N_0\le q$, $\Gamma(N_0)\ge a_0^2/12-3/4\ge(j-i)^2/3+1/4$. If $N_0>q$, then $a_0/6\ge q+1/2$, so
$\Gamma(q)\ge3q^2+3q$, while $j-i\le3q+1$ gives $(j-i)^2/3\le3q^2+2q+1/3$; the difference is $\ge q-1/3>0$ for $q\ge1$,
and $q=0$ forces $(i,j)=(1,2)$, where $3>1/3\ge\chi$.
\end{proof}

\begin{theorem}\label{thm:MP}
For $K\ge2$ and odd $1\le M\le2K-3$ with $\Delta_{K,M}\ne0$,
\begin{align*}
\vartheta\ge\Lambda(K,M)&:=\tfrac29\bar n^2(K+n_-)-\tfrac13\bar n^2+\tfrac19\bar n\\
&\ge\Bigl(\frac{\mu^2}{12}-\frac{\mu^3}{72}\Bigr)K^3-\Bigl(\frac\mu6+\frac{\mu^2}{24}\Bigr)K^2,\qquad\mu=M/K.
\end{align*}
\end{theorem}

\begin{proof}
For the $b^+b^+$ entries ($j\ge j'$, $N=\lfloor j/3\rfloor$, no terms $k\le-2$), (A)--(C) give
$v\ge(q+1)(1+2\varepsilon)+S(j)+S(j')$ with $S(j)=\sum_{t<j}2(1+\lfloor t/3\rfloor)\ge j^2/3$, so
$v\ge\chi_+(j)+\chi_+(j')$. For the $b^-b^-$ entries $v\ge0\ge\chi_-(i)+\chi_-(i')$. With Lemma~\ref{lem:MP} and symmetry,
$v(G_{bb'})\ge\chi_b+\chi_{b'}$ for all entries, so every Leibniz term has valuation $\ge2\sum\chi$. Now
$\sum_{i<n_-}\chi_-=-\bar nn_-(n_--1)/3$ and $\sum_{j<n_+}\chi_+=(S_2(n_+)-S_2(n_-))/3$ with $S_2(n)=\sum_{j<n}j^2$;
this gives the closed form. Writing $\bar n=M/2+\delta_1$ with $\delta_1=\pm\frac12$, $2\sum\chi-M^2(6K-M)/72$ equals
$KM/6+K/12-M^2/8-11M/72-1/24$ or $-KM/6+K/12-M^2/24+13M/72-1/8$; the second is smaller by
$(M(4K-M-4)+1)/12>0$, and its last three terms are positive.
\end{proof}

We put $\Lambda_\infty(\mu)=\mu^2/12-\mu^3/72$.

\section{Cyclotomic denominators}\label{sec:cyclo}

\subsection{Local setting}
Fix $d\ge1$ and a primitive $d$-th root of unity $\zeta$. Let $\cK=\QQ(\zeta)((\varpi))$, $\cO=\QQ(\zeta)[[\varpi]]$
and $v=\ord_\varpi$, extended to $\cK[X]$ as the Gauss valuation. Put $\tau=1/x$ and embed $\QQ(x)$ into $\cK$ by
$\tau\mapsto\zeta+\varpi$ (injective, since a nonzero polynomial cannot have all Taylor coefficients at $\zeta$ zero).
For $f\in\QQ(x)$, $v(f)$ is the order of $f$ at $x=\zeta^{-1}$, which is $v_{\Phi_d}(f)$. Hence
\[
n_d=-v(\Delta_{K,M}).
\]
$\tau$ is a unit of $\cO$, and is not a root of unity. Let $z=d\log(1+\varpi/\zeta)\in\varpi\cO$, so $v(z)=1$ and
$\tau^n=\zeta^ne^{nz/d}$ for all $n\in\ZZ$. Let $e$ be the order of $\zeta^2$ ($e=d$ for $d$ odd, $e=d/2$ for $d$ even).
For $a\in\ZZ$ put $r_a=\tau^{-2a}=x^{2a}$, $\omega_a=\zeta^{-2a}$ and $\eta_a=-2a/d$, so $r_a=\omega_ae^{z\eta_a}\in\cO^\times$.
The \emph{cluster points} are the $e$ elements of $\langle\zeta^2\rangle$; $\omega_a=\omega_c$ iff $a\equiv c\bmod e$.

In $\tau$ we have $\nu_k=k(k+1)\tau^{2k+1}/(1-\tau^{2k+1})$ for all $k\in\ZZ$, $\psi_N=\tau^{3N}/(1-\tau^{2N})^3$ and
$2x^a=2\tau^{-a}$. With $F(u)=\prod_{a=1}^M(u-r_a)$ we have $D_M=(-1)^M\tau^{M(M+1)}F$, so
$\Delta_{K,M}$ is a unit times $\det[L_X(u^{\ell+i+j}/F)]$.

\begin{lemma}\label{lem:local}
\textup{(F1)} If $k\notin\{0,-1\}$ and $\zeta^{2k+1}\ne1$, then $\nu_k\in\cO$. If $\zeta^{2k+1}=1$ (so $d$ is odd and
$d\mid2k+1$), then $\nu_k+dk(k+1)/((2k+1)z)\in\cO$.
\textup{(F2)} $\psi_N$ has a pole at $\zeta$ iff $e\mid N$, and then of order $3$. So $v(X-S_a)\ge-3$, and $X-S_a\in\cO[X]$
if $a<e$.
\textup{(F3)} For $a\ne c$: $v(r_a-r_c)=1$ if $a\equiv c\bmod e$, and $0$ otherwise.
\end{lemma}

\begin{proof}
(F1) is the case $q=u^k$ of Steps 2a and 2b in the proof of Lemma~\ref{lem:V} below. (F2): $1-\tau^{2N}$ has a zero at
$\zeta$ iff $\zeta^{2N}=1$, and it is simple because $x^{2N}-1$ is squarefree. (F3): if $a\not\equiv c$ then
$r_a-r_c\equiv\omega_a-\omega_c\not\equiv0\bmod\varpi$; if $a\equiv c$, $a\ne c$, then
$r_a-r_c=\omega_ae^{z\eta_c}(e^{z(\eta_a-\eta_c)}-1)$ and $\eta_a\ne\eta_c$.
\end{proof}

\subsection{Weighted order}
Let $\xi$ be an indeterminate and $\cB=\bigcup_m\varpi^m\cO[[\xi]]\subset\cK[[\xi]]$; for $B=\sum B_j\xi^j\in\cB$ put
$\|B\|=\min_jv(B_j)$. Then $\|B+C\|\ge\min(\|B\|,\|C\|)$, $\|BC\|\ge\|B\|+\|C\|$, and $\|dB/d\xi\|\ge\|B\|$. For a cluster
point $\omega$ let $\cO_\omega\subset\cK(u)$ be the ring of fractions whose denominator does not vanish at $u=\omega$, and
$\cE_\omega:\cO_\omega\to\cK[[\xi]]$ the ring homomorphism $u\mapsto\omega e^{z\xi}$. Since $\omega\ne0$,
$\cK[u,u^{-1}]\subset\cO_\omega$. For $g\in\cO_\omega$ with $\cE_\omega(g)\in\cB$ put $\wt_\omega(g)=\|\cE_\omega(g)\|$.

\begin{lemma}\label{lem:wt}
Let $\omega=\omega_\varrho$ be a cluster point.
\textup{(W0)} For $c\in\cK$, $\wt_\omega(c)=v(c)$; $\wt_\omega(u^k)=0$ for every $k\in\ZZ$; so $\wt_\omega(q)\ge0$ for
$q\in\cO[u^{\pm1}]$.
\textup{(W1)} $\wt_\omega(g+g')\ge\min$, $\wt_\omega(gg')\ge\wt_\omega(g)+\wt_\omega(g')$, and for
$q\in\cK[u^{\pm1}]$, $\wt_\omega(\theta(\theta+1)q)\ge\wt_\omega(q)-2$.
\textup{(W2)} If $a\equiv\varrho\bmod e$ then $\wt_\omega(u-r_a)\ge1$, and if moreover $a\ne0$ then
$\wt_\omega((u-r_a)^{-1})\ge-1$. If $a\not\equiv\varrho$, both weights are $\ge0$.
\end{lemma}

\begin{proof}
(W0) $\cE_\omega(u^k)=\omega^ke^{kz\xi}$ is a unit of $\cO[[\xi]]$. (W1) $\cE_\omega(\theta q)=z^{-1}\frac
d{d\xi}\cE_\omega(q)$, checked on monomials; apply twice. (W2) If $a\equiv\varrho$, $\cE_\omega(u-r_a)=\omega
(e^{z\xi}-e^{z\eta_a})=\omega z(\xi-\eta_a)U$ with $U=\sum_{j\ge1}z^{j-1}\bigl(\sum_{i<j}\xi^i\eta_a^{j-1-i}\bigr)/j!\in
1+z\cO[[\xi]]$; for $a\ne0$, $\xi-\eta_a$ is a unit of $\QQ[[\xi]]$. If $a\not\equiv\varrho$, the constant term
$\omega-r_a$ of $\cE_\omega(u-r_a)$ is a unit of $\cO$.
\end{proof}

\subsection{The vanishing lemma for Laurent polynomials}
For $q=\sum_kq_ku^k\in\cK[u,u^{-1}]$ put $L(q)=\sum_kq_k\nu_k$; this is $L_X$ on Laurent polynomials.

\begin{lemma}\label{lem:V}
Let $d\ge1$, $q\in\cK[u,u^{-1}]$ and $W=\min_{\omega\in\langle\zeta^2\rangle}\wt_\omega(q)$. No condition on the
support of $q$ is imposed.
\begin{enumerate}
\item[(a)] If $d$ is even, $v(L(q))\ge W-2$.
\item[(b)] If $d$ is odd, $L(q)=L_{\rm loc}(q)+z^{-1}J(q)$ with $v(L_{\rm loc}(q))\ge W-2$ and
$J(q)=-d\sum_{k\in\ZZ,\ d\mid2k+1}\frac{k(k+1)}{2k+1}q_k$ (both signs of $k$).
\item[(c)] If $q\in\cO[u^{\pm1}]$: $v(L(q))\ge0$ for $d$ even; $v(L_{\rm loc}(q))\ge0$ and $v(J(q))\ge0$ for $d$ odd;
and $J(q)=0$ if every $k\in\supp q$ has $|2k+1|<d$.
\end{enumerate}
\end{lemma}

\begin{proof}
We may assume $q\ne0$; then $W$ is finite, since the $\xi^j$-coefficient of $\cE_\omega(q)$ is
$(z^j/j!)\sum_kq_k\omega^kk^j$ and the Vandermonde matrix $[k^j]$ is invertible.

\emph{Step 1.} Put $\mathfrak h=\theta(\theta+1)q=\sum_kk(k+1)q_ku^k$ and $f(y)=y\,\mathfrak h(y^2)=\sum_nf_ny^n$, a Laurent
polynomial supported on odd $n$, with $f_{2k+1}=k(k+1)q_k$. Then $L(q)=\sum_{n\ \rm odd}f_n\tau^n/(1-\tau^n)$, a finite
sum; $1-\tau^n\ne0$.

\emph{Step 2.} Fix an odd $n$ and put $c=\zeta^n$.
(2a) If $c\ne1$, $g_c(w)=ce^w/(1-ce^w)=\sum_ja_{c,j}w^j\in\QQ(\zeta)[[w]]$. The substitution $w\mapsto nz/d$ is a
continuous ring map $\QQ(\zeta)[[w]]\to\cO$ (as $v(nz/d)=1$) sending $ce^w$ to $\tau^n$; hence
$\tau^n/(1-\tau^n)=\sum_ja_{c,j}(n/d)^jz^j$.
(2b) If $c=1$ (only for $d$ odd and $d\mid n$), $e^w/(1-e^w)=-w^{-1}+h_0(w)$ with $h_0\in\QQ[[w]]$, and the substitution
is a continuous field map $\QQ((w))\to\cK$; hence $\tau^n/(1-\tau^n)=-d/(nz)+\sum_jb_j(n/d)^jz^j$.
Neither case uses the sign of $n$.

\emph{Step 3.} For a residue $N\bmod d$ and $j\ge0$ put $S_{N,j}=\sum_{n\equiv N}f_nn^j$ (finite). Inserting Step 2,
\[
L(q)=\sum_{N:\zeta^N\ne1}\sum_{j\ge0}a_{\zeta^N,j}d^{-j}z^jS_{N,j}+[d\ \text{odd}]\Bigl(\sum_{j\ge0}b_jd^{-j}z^jS_{0,j}
-\frac dz\sum_{d\mid n}\frac{f_n}n\Bigr).
\]
The last term is $z^{-1}J(q)$. Put $L_{\rm loc}=L-z^{-1}J$; it is a sum of terms $\alpha z^jS_{N,j}$ with $\alpha\in\QQ(\zeta)$.

\emph{Step 4.} $S_{N,j}=j!\,[w^j]R_N(w)$ with $R_N(w)=\sum_{n\equiv N}f_ne^{nw}$, and, since $(\zeta^te^w)^n=\zeta^{tn}e^{nw}$
for all $n\in\ZZ$,
\[
R_N(w)=\frac1d\sum_{t=0}^{d-1}\zeta^{-tN}f(\zeta^te^w).
\]

\emph{Step 5.} $f(\zeta^te^w)=\zeta^te^w\,\mathfrak h(\omega_{(t)}e^{2w})$ with $\omega_{(t)}=\zeta^{2t}\in\langle\zeta^2\rangle$.
The substitution $\xi\mapsto2w/z$ is a ring isomorphism $\cK[[\xi]]\to\cK[[w]]$ sending $\cE_\omega(\mathfrak h)$ to
$\mathfrak h(\omega e^{2w})$. By (W1), $\cE_\omega(\mathfrak h)=\sum_iB_i\xi^i$ with $v(B_i)\ge W-2$, so
$v([w^i]\mathfrak h(\omega e^{2w}))\ge W-2-i$, hence $v([w^j]f(\zeta^te^w))\ge W-2-j$, hence $v(S_{N,j})\ge W-2-j$ and
every term $\alpha z^jS_{N,j}$ has valuation $\ge W-2$. The double sums converge, since $v(z^jS_{N,j})\ge j+\min v(f_n)$.
This proves (a) (for $d$ even no residue has $\zeta^N=1$) and (b). Only the cluster points $\omega_{(t)}$ are evaluated;
$u=0$ never is.

(c) For $q\in\cO[u^{\pm1}]$, Step 2 gives $\nu_k\in\cO$ if $d\nmid2k+1$ and $\nu_k+dk(k+1)/((2k+1)z)\in\cO$ if $d\mid2k+1$;
summing gives the integrality claims. A term of $J$ needs $k(k+1)\ne0$ and $d\mid2k+1$, impossible if
$0<|2k+1|<d$.
\end{proof}

The one-sided clause ``$J(q)=0$ if $\deg q<(d-1)/2$'', valid for polynomials, is false for Laurent polynomials:
$q=u^{-(d+1)/2}$ has $2k+1=-d$.

\subsection{Entries}
Let $\ell\in\ZZ$, let $Z,Z'$ be finite multisets of integers, $p=\prod_{a\in Z}(u-r_a)\prod_{a\in Z'}(u-r_a)$, and for
$\varrho\in\ZZ/e$ put
\begin{gather*}
n_\varrho=\#\{a\in Z\sqcup Z':a\equiv\varrho\},\qquad m_\varrho=\#\{1\le a\le M:a\equiv\varrho\bmod e\},\\
A_\varrho=n_\varrho-m_\varrho,\qquad \Omega=\min_\varrho A_\varrho-2 .
\end{gather*}

\begin{lemma}\label{lem:decomp}
\textup{(i)} There is a unique $Q\in\cK[u^{\pm1}]$ with $u^\ell p-QF\in\cK[u]$ of degree $<M$. It lies in
$\cO[u^{\pm1}]$, with $\supp Q\subset[\ell,\max(-1,\ell+\deg p-M)]$ if $\ell<0$ and $\supp Q\subset[0,\ell+\deg p-M]$ if
$\ell\ge0$. It is the polynomial part at $\infty$ plus the principal part at $0$ of $u^\ell p/F$.
\textup{(ii)} $u^\ell p/F=Q+\sum_{a=1}^MR_a/(u-r_a)$ with $R_a=r_a^\ell p(r_a)/F'(r_a)$.
\textup{(iii)} For $a\equiv\varrho$: $R_a=0$ if $a\in Z\cup Z'$, and $v(R_a)\ge A_\varrho+1$ in any case.
\textup{(iv)} $\wt_\omega(Q)\ge\Omega+2$ for every cluster point $\omega$.
\end{lemma}

\begin{proof}
(i) For $\ell\ge0$ divide $u^\ell p$ by the monic $F\in\cO[u]$. For $\ell=-n<0$ divide $p=A_1F+B_1$ ($\deg B_1<M$);
$F(0)=\prod(-r_a)$ is a unit, so $F$ is a unit of $\cO[[u]]$; let $T$ be the truncation of $B_1F^{-1}$ to degree $<n$.
Then $B_1-TF=u^nR'$ with $\deg R'<M$, and $Q=u^\ell(A_1+T)$ has the stated support. Uniqueness: if $(Q-Q')F$ is a
polynomial of degree $<M$ and $F(0)\ne0$, then $Q-Q'$ is a polynomial, hence $0$. The remainder $R'/F$ is regular at
$0$ and vanishes at $\infty$, which gives the last sentence.
(ii) Lagrange interpolation of $R'$ at the distinct $r_a$, with $R'(r_a)=r_a^\ell p(r_a)$.
(iii) $v(r_a^\ell)=0$; $v(p(r_a))\ge n_\varrho$ by (F3), and $p(r_a)=0$ if $a\in Z\cup Z'$; $v(F'(r_a))=m_\varrho-1$
exactly, by (F3).
(iv) Fix $\omega=\omega_\varrho$. In $\cO_\omega$, $Q=u^\ell pF^{-1}-\sum_aR_a(u-r_a)^{-1}$ (all $a\ne0$). By (W0)--(W2),
$\wt_\omega(u^\ell pF^{-1})\ge0+n_\varrho-m_\varrho=A_\varrho$; a polar term with $a\equiv\varrho$ has weight
$\ge v(R_a)-1\ge A_\varrho$; one with $a\equiv\varrho'\ne\varrho$ has weight $\ge v(R_a)\ge A_{\varrho'}+1$.
\end{proof}

$Q$ must be treated as a whole in (iv): its nonnegative and negative parts do not satisfy the bound separately in
general. The window $\ell$ enters (iv) only through $\wt_\omega(u^\ell)=0$, and enters the $J$-terms only through the
support in (i).

\begin{corollary}\label{cor:Qbound}
$v(L(Q))\ge\max(0,\Omega)$ for $d$ even; $v(L_{\rm loc}(Q))\ge\max(0,\Omega)$ and $v(J(Q))\ge0$ for $d$ odd.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:decomp}(iv) and Lemma~\ref{lem:V}(a),(b) give $\ge\Omega$; Lemma~\ref{lem:decomp}(i) and
Lemma~\ref{lem:V}(c) give $\ge0$.
\end{proof}

Put $\mu_a=L_X((u-r_a)^{-1})$. Since $(u-r_a)^{-1}=-r_a^{-1}(1-w^au)^{-1}$, $\mu_a=-2r_a^{-1}\tau^{-a}(X-S_a)$, and by (F2)
\begin{equation}\label{eq:mua}
v(\mu_a)\ge-3\cdot[a\ge e].
\end{equation}
By Lemma~\ref{lem:decomp}(ii) and linearity,
\begin{equation}\label{eq:entry}
L_X(u^\ell p/F)=L(Q)+\sum_{a=1}^MR_a\mu_a .
\end{equation}
In particular, for every pole term with $a\notin Z\cup Z'$, $v(R_a\mu_a)\ge A_\varrho+1-3=A_\varrho-2\ge\Omega$.

A family $b_0,\dots,b_{K-1}\in\cO[u]$ is \emph{admissible} if $\deg b_i<K$ and its transition matrix $T$ from
$1,u,\dots,u^{K-1}$ lies in $\mathrm{GL}_K(\cO)$. Then $[L_X(u^\ell b_ib_j/F)]=T\,[L_X(u^{\ell+i+j}/F)]\,T^{T}$, so
\begin{equation}\label{eq:basis}
n_d=-v\bigl(\det[L_X(u^\ell b_ib_j/F)]\bigr),
\end{equation}
and if real numbers $\alpha_i$ satisfy $\alpha_i+\alpha_j\le v(L_X(u^\ell b_ib_j/F))$ for all $i,j$, then
$n_d\le-2\sum_i\alpha_i$ (Leibniz).

\subsection{The bounds}
Let
\begin{align*}
c(m)&=\sum_{j=0}^{m-2}\max(0,m+2-2j),& c'(m)&=\sum_{j=0}^{m-1}\max(0,m+2-2j),\\
\ct(m)&=1+\sum_{j=0}^{m-2}\max(1,m+2-2j),& \ct'(m)&=\sum_{j=0}^{m-1}\max(1,m+2-2j).
\end{align*}
For $1\le e\le M$ put $W_e(M)=\sum_{\varrho=1}^{e-1}c(m_\varrho)+c'(m_e)$, and for odd $d\le M$ put
$\Wt_d(M)=\sum_{\varrho=1}^{d-1}\ct(m_\varrho)+\ct'(m_d)$, with class sizes $m_\varrho$ counted in $\{1,\dots,M\}$ (the
class $\varrho=e$ consists of the multiples of $e$). For $K,M,e\ge1$ write $K=Pe+C$ and $M=qe+s_0$ with
$0\le C,s_0<e$, and put
\[
A_{\rm RR}(K,M,e)=2K-eP(P-1)-2PC+qK+Ps_0+\min(C,s_0).
\]

\begin{lemma}\label{lem:R}
$A_{\rm RR}(K,M,e)=K(M-K+3e)/e-\delta$, where $\delta=C(s_0-C)/e$ if $C\le s_0$ and $\delta=(C-s_0)(e-C)/e$ if $C>s_0$. In
particular $0\le\delta\le e/4$, and $A_{\rm RR}=2K+\min(K,M)$ if $e>\max(K,M)$.
\end{lemma}

\begin{proof}
Expand $K(M-K)/e=K(q-P)+P(s_0-C)+C(s_0-C)/e$ and compare. If $e>K,M$ then $P=q=0$, $C=K$, $s_0=M$.
\end{proof}

\begin{namedthm}{B}\label{thm:B}
Let $K\ge2$, $M$ odd with $1\le M\le K$, and $d\ge1$. Then $n_d\le B(K,M,d)$, the minimum of the bounds in the following
table that apply to $d$.
\begin{center}
\small
\begin{tabular}{lll}
\toprule
$d$ & bound & proof\\
\midrule
$d=2e$, $e\le M$ & $W_e(M)$ & Proposition~\ref{prop:cluster}\\
$d=2e$, any $e$ & $A_{\rm RR}(K,M,e)$ & Proposition~\ref{prop:RR}\\
$d=2e$, $e>M$ & $0$ & Proposition~\ref{prop:rows}\\
$d$ odd, $3\le d\le M$ & $W_d(M)+\max(0,2K-M-d)$ & Proposition~\ref{prop:cluster}\\
$d$ odd, $3\le d\le M$ & $\Wt_d(M)+K-M$ & Proposition~\ref{prop:extras}\\
$d$ odd, $d>M$ & $\max(0,2K-M-d)$ & Proposition~\ref{prop:rows}\\
$d=1$ & $c'(M)+\max(0,2K-M-3)$ & Proposition~\ref{prop:cluster}\\
\bottomrule
\end{tabular}
\end{center}
\end{namedthm}

Negative values of $B$ are proved common zeros. For example, Lemma~\ref{lem:R} gives
$A_{\rm RR}(K,M,1)=K(M-K+3)$, which is negative for $M<K-3$; then $\Phi_2$ divides every $\delta_j$ to that order. We first describe the $J$-part of the monomial matrix.

\begin{lemma}\label{lem:Jrows}
Let $d$ be odd, $H=[L_X(u^{\ell+i+j}/F)]$, and write $H=H^0+z^{-1}J$ with $J_{ij}=J(Q_{\ell+i+j})$, where $Q_n$ is the
Laurent part of $u^n/F$. Then $J=\sum_{i\in\mathcal R}e_i\rho_i^T$ with $\rho_i\in\cO^K$ and
$|\mathcal R|\le\min(K,p_d)$, where $p_d=\max(0,2K-M-d)$ for $d\ge3$ and $p_1=\max(0,2K-M-3)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:decomp}(i) with $p=1$, $\supp Q_n\subset[0,n-M]$ for $n\ge0$ and $\subset[n,-1]$ for $n<0$, and
$Q_n\in\cO[u^{\pm1}]$. A nonzero $J(Q_n)$ needs some $k\notin\{0,-1\}$ in $\supp Q_n$ with $d\mid2k+1$; the least such
$k\ge1$ is $k^+=(d-1)/2$ ($k^+=1$ for $d=1$) and the largest such $k\le-2$ is $k^-=-(d+1)/2$ ($k^-=-2$ for $d=1$). So
$J_{ij}\ne0$ only if $n=\ell+i+j\ge M+k^+$ or $n\le k^-$. In the window $[\ell,\ell+2K-2]$ these are the top $p^+$ and
the bottom $p^-$ antidiagonals, with $p^+=\max(0,\ell+2K-1-M-k^+)$ and $p^-=\max(0,k^--\ell+1)$; at
$\ell=(M-2K+1)/2$ both equal $(2K-M-d)/2$ for $d\ge3$ and $(2K-M-3)/2$ for $d=1$ (when nonnegative). An entry on a top
antidiagonal has $i\ge K-p^+$, one on a bottom antidiagonal has $i\le p^--1$. Take $\mathcal R$ to be these rows. The
entries of $J$ lie in $\cO$ by Lemma~\ref{lem:V}(c).
\end{proof}

\begin{proposition}[Row count]\label{prop:rows}
If $d$ is odd and $d>M$, then $n_d\le\min(K,\max(0,2K-M-d))$. If $d=2e$ is even and $e>M$, then $n_d\le0$.
\end{proposition}

\begin{proof}
Here the classes of $\{1,\dots,M\}$ mod $e$ are singletons, so $v(F'(r_a))=0$; $a\le M<e$, so $X-S_a\in\cO[X]$; and $R_a\in\cO$.
So all pole terms in~\eqref{eq:entry} lie in $\cO[X]$, and $L(Q_n)\in\cO$ for $d$ even, $L_{\rm loc}(Q_n)\in\cO$ for $d$
odd (Lemma~\ref{lem:V}(c)). For $d$ even every entry of $H$ is in $\cO[X]$. For $d$ odd the rows in $\mathcal R$ of
Lemma~\ref{lem:Jrows} have entries of valuation $\ge-1$ and the others $\ge0$, so every Leibniz term has valuation
$\ge-|\mathcal R|$.
\end{proof}

\begin{proposition}[Cluster basis]\label{prop:cluster}
Let $1\le e\le M\le K$. Then $n_d\le W_e(M)+[d\ \text{odd}]\cdot\min(K,p_d)$, with $p_d$ as in Lemma~\ref{lem:Jrows}. For
$d=1$ this is $c'(M)+\max(0,2K-M-3)$.
\end{proposition}

\begin{proof}
\emph{Basis.} For a class $\varrho$ with nodes $a_1<\dots<a_m$ in $\{1,\dots,M\}$ ($m=m_\varrho\ge1$, as $e\le M$) let
$F_\varrho=\prod_{a\equiv\varrho}(u-r_a)$ and $N_{\varrho,j}=(F/F_\varrho)\prod(\text{top $j$ nodes of }\varrho)$,
$0\le j<m$. Add $Fu^i$ for $0\le i<K-M$ (this needs $M\le K$). Modulo $\varpi$, $F\equiv\prod_\varrho(u-\omega_\varrho)^{m_\varrho}$ with
distinct $\omega_\varrho$, and $N_{\varrho,j}$ reduces to zero in every factor of the Chinese remainder decomposition
except the $\varrho$-th, where it is a unit times $(u-\omega_\varrho)^j$. So the $N_{\varrho,j}$ reduce to a basis of the
polynomials of degree $<M$, and the family is admissible.

\emph{The $J$-split.} For $d$ odd write $H=H^0+z^{-1}\sum_{i\in\mathcal R}e_i\rho_i^T$ (Lemma~\ref{lem:Jrows}). Then
$G:=THT^T=G^0+z^{-1}\sum_{i\in\mathcal R}(Te_i)(T\rho_i)^T$, where $G^0=TH^0T^T$ has entries
$L_{\rm loc}(Q)+\sum_aR_a\mu_a$ (the same decomposition~\eqref{eq:entry} with $L$ replaced by $L_{\rm loc}$, which is
linear). For $d$ even, $\mathcal R=\emptyset$ and $L_{\rm loc}=L$.

\emph{Entries of $G^0$.} By Lemma~\ref{lem:V}(c), $L_{\rm loc}(Q)\in\cO$. An entry involving some $Fu^i$ is the value at
a Laurent polynomial over $\cO$: valuation $\ge0$. For $N_{\varrho,j},N_{\varrho',k}$ with $\varrho\ne\varrho'$, $F$
divides the product, so there are no pole terms: valuation $\ge0$. For $N_{\varrho,j},N_{\varrho,k}$ the pole terms sit at
the bottom $m-\max(j,k)$ nodes of $\varrho$, where $v(R_a)\ge j+k-(m-1)$, so by~\eqref{eq:mua}
$v(R_a\mu_a)\ge j+k-m+1-3[a\ge e]$. Every node $a\ge e$; the only exception is $a_1=\varrho$ for $\varrho<e$. Hence
the entry has valuation $\ge\min(0,j+k-m-2)$, and $\ge0$ if $\varrho<e$ and $\max(j,k)=m-1$ (only the node $a_1$ remains).

\emph{Weights.} $\alpha(Fu^i)=0$; $\alpha_{\varrho,j}=-\max(0,(m+2)/2-j)$, except $\alpha_{\varrho,m-1}=0$ for $\varrho<e$.
All weights are $\le0$. If neither weight is capped, $\alpha_{\varrho,j}+\alpha_{\varrho,k}=j+k-m-2$; if
$k\ge(m+2)/2$, then $\alpha_{\varrho,j}\le j-(m+2)/2\le j+k-m-2$; if both are capped, $j+k\ge m+2$. So
$\alpha_b+\alpha_{b'}\le v(G^0_{bb'})$ for all entries, and
$-2\sum\alpha=\sum_{\varrho<e}c(m_\varrho)+c'(m_e)=W_e(M)$.

\emph{Determinant.} Expand $\det G$ multilinearly in the columns. A term taking a set $S$ of columns from the rank
$\le|\mathcal R|$ part vanishes if $|S|>|\mathcal R|$. Otherwise, by Laplace expansion along $S$, it is $z^{-|S|}$ times a
sum of products of a minor with entries in $\cO$ and a complementary minor of $G^0$ of size $K-|S|$, whose valuation is
$\ge\sum_{\text{rows}}\alpha+\sum_{\text{columns}}\alpha\ge2\sum\alpha$ because $\alpha\le0$. So
$v(\det G)\ge2\sum\alpha-|\mathcal R|$. For $d=1$ there is one class, $e=1$, all nodes are singular, and
$W_1(M)=c'(M)$.
\end{proof}

\begin{proposition}[Round robin]\label{prop:RR}
For $d=2e$ even, $n_d\le A_{\rm RR}(K,M,e)$.
\end{proposition}

\begin{proof}
Take $b_i=\prod_{a=1}^i(u-r_a)$, $0\le i<K$; it is monic with coefficients in $\cO$, so admissible. Its nodes run up to
$K-1$ and may exceed $M$; they are zeros, not poles. Let $n_\varrho(i)=\#\{1\le a\le i:a\equiv\varrho\}$ and
$\Omega_{ij}=\min_\varrho(n_\varrho(i)+n_\varrho(j)-m_\varrho)-2$. There are no $J$-terms. By~\eqref{eq:entry},
Lemma~\ref{lem:decomp}(iii) with~\eqref{eq:mua}, and Corollary~\ref{cor:Qbound}, $v(L_X(u^\ell b_ib_j/F))\ge\Omega_{ij}$.
Put $t_i=\min_\varrho(n_\varrho(i)-m_\varrho/2)$ and $\alpha_i=t_i-1$; a sum of minima is at most the minimum of the
sums, so $\alpha_i+\alpha_j\le\Omega_{ij}$, and $n_d\le2K-2\sum_it_i$. For $i=pe+c$ ($0\le c<e$) we have
$n_\varrho(i)=p+[\varrho\le c]$ and $m_\varrho=q+[\varrho\le s_0]$ for $\varrho\in\{1,\dots,e\}$, so
$t_i=p-q/2-\frac12[c<s_0]$ (the class $\varrho=e$ always attains $p-q/2$, and a class $c<\varrho\le s_0$ attains
$p-q/2-\frac12$). Summing, with $\sum_ip=eP(P-1)/2+PC$ and $\sum_i[c<s_0]=Ps_0+\min(C,s_0)$, gives
$2K-2\sum t_i=A_{\rm RR}$.
\end{proof}

\begin{proposition}[Cluster basis with extras]\label{prop:extras}
For odd $3\le d\le M\le K$, $n_d\le\Wt_d(M)+K-M$.
\end{proposition}

\begin{proof}
Use the basis of Proposition~\ref{prop:cluster}. By (F1), $v(L(Q))\ge-1$ for $Q\in\cO[u^{\pm1}]$. Entries involving an
extra $Fu^i$, and entries between different classes, have valuation $\ge-1$. In a class $\varrho$ (size $m$) the
pole terms give $v\ge j+k-m+1-3[a\ge d]$, so the entry is $\ge\min(j+k-m-2,-1)$, and $\ge-1$ if $\varrho<d$ and
$\max(j,k)=m-1$. Take $\alpha=-\frac12$ on the extras and $\alpha_{\varrho,j}=-\max(\frac12,(m+2)/2-j)$, except
$\alpha_{\varrho,m-1}=-\frac12$ for $\varrho<d$. All weights are $\le-\frac12$, which covers the entries $\ge-1$, and
$\alpha_{\varrho,j}\le j-(m+2)/2$ covers the rest. Then $-2\sum\alpha=\sum_{\varrho<d}\ct(m_\varrho)+\ct'(m_d)+(K-M)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
The table collects Propositions~\ref{prop:rows}--\ref{prop:extras}; for odd $3\le d\le M\le K$, $2K-M-d\ge0$, and
$\min(K,p_d)\le p_d$.
\end{proof}

\begin{remark}\label{rem:Bsize}
From the table: $B(K,M,d)=0$ for odd $d\ge2K-M$ and for even $d>2K$ (Lemma~\ref{lem:R}); since $c(m),c'(m)\le
(m+3)^2/4$ and $m_\varrho\le M/e+1$, $W_e(M)\le(M+4e)^2/(4e)$; and $A_{\rm RR}\ge-K(K-M)/e-e/4$. Hence, for $M\le K$,
$|B(K,M,d)|\le14(K^2/d+K)$ for every $d$.
\end{remark}

\section{Summation}\label{sec:psum}

Throughout, $\mu=M/K$ and $a_\mu=(1-\mu)/\mu$.

\subsection{The degree bound}
\begin{namedthm}{P2}\label{thm:P2}
Let $M$ be odd with $2K+2\le3M\le3K$, and put $\cb(\mu)=\mu^3/16-\mu^2/8+3\mu/4-1/6$. Then
\begin{gather*}
\CB(K,M)=\cb(\mu)K^3+\frac{(\mu+2)^2}{16}K^2+\rho,\\
-\frac{7M}{24}-\frac{5K}{12}-\frac{11}6\le\rho\le\frac{5M}{48}+\frac{3K}8+\frac43 .
\end{gather*}
\end{namedthm}

\begin{proof}
Put $c_w=M+2K-1-4w$, $A_w=M-w$, $w_0=(2K-M-1)/2$, $w_1=(M+2K-2)/4$ and $N=\lceil w_1\rceil$; the hypothesis gives
$0<w_0<w_1\le M-1$ and $N\le\min(M,K)$. Let $f(w)=\max_{a\le A_w}(-a^2+c_wa)=c_w^2/4-(c_w/2-A_w)_+^2$; so
$f=(M-w)(2K-1-3w)$ on $[0,w_0]$ and $f=c_w^2/4$ on $[w_0,N]$, $f$ is $C^1$ with $f''\in\{6,8\}$, and $f\ge0$.
\emph{Upper bound.} With $w=j-l$, strict increase gives $1\le a_l\le A_w$. For $w\ge w_1$, $c_w\le1$ and
$\max_{1\le a\le A_w}a(c_w-a)\le0$; for $w<w_1$ it is $\le f(w)$. So $\CB\le\sum_{w=0}^{N-1}f(w)$.
\emph{Lower bound.} Take $j=N$ and $a_l=\min(A_w,\lfloor c_w/2\rfloor)$: for $w\le N-1$, $c_w\ge2$, so $1\le a_l\le A_w$,
and $a_l$ increases strictly with $l$. Each term is $\ge f(w)-\frac14$. So $\CB\ge\sum_{w<N}f(w)-N/4$.
\emph{Euler--Maclaurin.} $\sum_{w=0}^{N-1}f(w)=\int_0^Nf+\frac{f(0)-f(N)}2+\frac{f'(N)-f'(0)}{12}+R$ with
$|R|\le\frac1{12}\int_0^N|f''|\le\frac{2N}3$. Here $\int_0^{w_1}f=I:=((M+2K-1)^3-1)/48-(2K-M-1)^3/24$,
$\int_{w_1}^Nf\in[0,\frac7{12})$, $f(0)=M(2K-1)$, $f(N)\in[0,\frac94)$, $f'(0)=-(2K-1)-3M$ and $f'(N)\in[-2,6)$. Collecting,
\[
I+\tfrac{M(2K-1)}2+\tfrac{2K+3M}{12}-\tfrac{11}8-\tfrac{11N}{12}\le\CB\le I+\tfrac{M(2K-1)}2+\tfrac{2K+3M}{12}+1+\tfrac{2N}3,
\]
and $I+M(2K-1)/2+(2K+3M)/12=\cb(\mu)K^3+(\mu+2)^2K^2/16-M/16+K/24$. With $N\le(M+2K+2)/4$ this gives the range of $\rho$.
\end{proof}

\subsection{The cyclotomic bound}
Let $g$ and $\tilde g$ be the functions on $(0,1]$ that interpolate $c(m)/m$ and $\ct(m)/m$ linearly between the nodes
$x=1/m$; on $[1/(m+1),1/m]$, $xg(x)=(c(m+1)-c(m))x+((m+1)c(m)-mc(m+1))x^2$, and likewise for $\tilde g$. Put
\[
C(\mu)=\frac{8\mu^2}{\pi^2}I_e+\frac{4\mu^2}{\pi^2}I_o+\frac4{\pi^2}I_{\rm big},
\]
\begin{gather*}
I_e=\int_0^1\min\Bigl(\mu g(x),3-\frac{a_\mu}x\Bigr)x\,dx,\qquad
I_{\rm big}=\int_\mu^{2-\mu}(2-\mu-v)v\,dv,\\
I_o=\int_0^1\min\bigl(\mu g(x)+2-\mu-\mu x,\ \mu\tilde g(x)+1-\mu\bigr)x\,dx .
\end{gather*}
Let $U(K,M)=\sum_d\varphi(d)U_d$, where $U_d$ is $B(K,M,d)$ with $A_{\rm RR}$ replaced by $K(M-K+3e)/e$; explicitly, for odd
$3\le M\le K$: $U_{2e}=\min(W_e(M),K(M-K+3e)/e)$ for $e\le M$, $U_{2e}=0$ for $e>M$; $U_d=\min(W_d(M)+2K-M-d,\Wt_d(M)+K-M)$
for odd $3\le d\le M$; $U_d=\max(0,2K-M-d)$ for odd $d>M$; $U_1=c'(M)+2K-M-3$. By Lemma~\ref{lem:R} ($\delta\ge0$) and
$\varphi\ge0$,
\begin{equation}\label{eq:cBU}
c_B:=\sum_d\varphi(d)B(K,M,d)\le U(K,M).
\end{equation}

\begin{namedthm}{P1}\label{thm:P1}
Let $K\ge3$ and $M$ odd with $2K/3<M\le K$. With $\eta_o(Y)=\frac54+\frac14\log Y$ and $\eta_e(Y)=\frac{15}2+\frac32\log Y$,
\[
U(K,M)\le C(\mu)K^3+E_{\rm up},
\]
\begin{multline*}
E_{\rm up}=KM\eta_e(M)\bigl(\tfrac{7\mu}4+3\bigr)+KM\eta_o(M)\bigl(5+\tfrac\mu6\bigr)+4M(K-M)\eta_o(2K)\\
+\tfrac{3M(M+1)}2+\tfrac{3(M+1)^2}4+c'(M)+2K .
\end{multline*}
In particular $U(K,M)\le C(\mu)K^3+O(K^2\log K)$ uniformly in $\mu\in(2/3,1]$.
\end{namedthm}

The proof rests on four lemmas.

\begin{lemma}\label{lem:chord}
For $m\ge4$, $c(m)=((m+3)^2-[m\ \text{even}])/4$ and $\ct(m)=c(m)+\lfloor m/2\rfloor-1$; for all $m\ge1$,
$c'(m)-c(m)=\max(0,4-m)$ and $\ct'(m)-\ct(m)=\max(0,3-m)$. For $1\le e\le M$, $M=qe+s_0$:
$W_e(M)=Mg(e/M)+\max(0,4-q)$ and $\Wt_e(M)=M\tilde g(e/M)+\max(0,3-q)$.
\end{lemma}

\begin{proof}
The positive terms of $c(m)$ are those with $j\le\lfloor(m+1)/2\rfloor$, which gives the closed form; $\ct-c$ counts
the terms with $m+2-2j\le0$ plus one. The class sizes are $q+1$ ($s_0$ classes) and $q$ (the other $e-s_0$, including
the class $e$), so $W_e(M)=s_0c(q+1)+(e-s_0)c(q)+(c'(q)-c(q))$, and $Mg(e/M)=s_0c(q+1)+(e-s_0)c(q)$ by the chord formula.
\end{proof}

\begin{lemma}\label{lem:BV}
$xg(x)$ increases on $(0,\frac12]$ and decreases on $[\frac12,1]$, with limit $\frac14$ at $0$, maximum $1$ and value $0$
at $1$; so its total variation is $\frac74$. $x\tilde g(x)$ increases on $(0,\frac23]$ and decreases on $[\frac23,1]$,
with limit $\frac14$, maximum $\frac43$ and value $1$; its total variation is $\frac{17}{12}$.
\end{lemma}

\begin{proof}
On $[1/(m+1),1/m]$ with $m\ge4$, $xg=\alpha x+\beta x^2$ has affine derivative. With $m=2p$ resp.\ $2p+1$, the closed forms
give $(\alpha,\beta)=(p+2,-(p-1)(p+2))$ in both cases for $g$, and $(p+2,-(p-1)(p+1))$ resp.\ $(p+3,-p(p+2))$ for $\tilde g$;
the derivative is positive at both ends in all four cases. At the right end $x=1/m$, where it is smaller, it equals
$(p+2)/p$ and $3(p+2)/(2p+1)$ for $g$ ($m=2p$, $2p+1$), and $(2p+1)/p$ and $3(p+1)/(2p+1)$ for $\tilde g$. On
$[\frac14,1]$, $g=4-4x$ and $\tilde g=4-3x$.
\end{proof}

Put $F_e(x)=\min(\mu g(x),3-a_\mu/x)$ and $F_o(x)=\min(\mu g(x)+2-\mu-\mu x,\mu\tilde g(x)+1-\mu)$. By
Lemma~\ref{lem:chord}, with $x=e/M$ resp.\ $x=d/M$ (so that $K(M-K+3e)/e=K(3-a_\mu/x)$ and $2K-M-d=K(2-\mu-\mu x)$),
\begin{equation}\label{eq:UF}
\begin{aligned}
KF_e(e/M)&\le U_{2e}\le KF_e(e/M)+3&&(e\le M),\\
KF_o(d/M)&\le U_d\le KF_o(d/M)+3&&(d\ \text{odd},\ 3\le d\le M).
\end{aligned}
\end{equation}
By Lemma~\ref{lem:BV}, $\psi_e(x)=xF_e(x)$ and $\psi_o(x)=xF_o(x)$ extend continuously to $[0,1]$ with
$|\psi_e(1)|+\mathrm{TV}(\psi_e)\le\frac{7\mu}4+3$ and $|\psi_o(1)|+\mathrm{TV}(\psi_o)\le5+\frac\mu6$. Indeed
$\mathrm{TV}\min(f,h)\le\mathrm{TV}f+\mathrm{TV}h$; $\psi_e(1)=0$; $\mathrm{TV}((2-\mu)x-\mu x^2)\le2$ and
$\mathrm{TV}((1-\mu)x)=1-\mu$, so $\mathrm{TV}(\psi_o)\le3+\frac{13\mu}6$; and $|\psi_o(1)|=\min(2-2\mu,1)=2-2\mu$.

\begin{lemma}\label{lem:totient}
Let $E_o(y)=\sum_{n\le y,\,n\ \rm odd}\varphi(n)/n-4y/\pi^2$ and $E_e(y)=\sum_{e\le y}\varphi(2e)/e-8y/\pi^2$. For $y\ge1$,
$|E_o(y)|\le\eta_o(y)$ and $|E_e(y)|\le\eta_e(y)$; for $0\le y<1$, $|E_o|\le4/\pi^2$ and $|E_e|\le8/\pi^2$.
\end{lemma}

\begin{proof}
Since $\varphi(n)/n=\sum_{d\mid n}\mu(d)/d$,
\[
\sum_{\substack{n\le y\\ n\ \rm odd}}\frac{\varphi(n)}n=\sum_{\substack{d\le y\\ d\ \rm odd}}\frac{\mu(d)}d\Bigl(\frac
y{2d}+\theta_d\Bigr),\qquad|\theta_d|\le\tfrac12,
\]
and $\sum_{d\ \rm odd}\mu(d)/d^2=8/\pi^2$. The tail of this series beyond $y$ contributes at most
$\frac y2(y^{-2}+(2y)^{-1})$, and $\sum_{d\le y,\ d\ \rm odd}1/d\le1+\frac12\log y$. For the even class,
\[
\sum_{e\le y}\frac{\varphi(2e)}e=2\Bigl[\sum_{\substack{d\le y\\ d\ \rm odd}}\frac{\mu(d)}d\Bigl\lfloor\frac
yd\Bigr\rfloor+\sum_{\substack{d\le2y\\ d\ \rm even}}\frac{\mu(d)}d\Bigl\lfloor\frac{2y}d\Bigr\rfloor\Bigr],
\]
with main term $2[8y/\pi^2-4y/\pi^2]$, since $\sum_{d\ \rm even}\mu(d)/d^2=-2/\pi^2$. The fractional parts contribute at
most $2[(1+\frac12\log y)+\frac12(1+\frac12\log y)]$ (only squarefree $d$ count, and an even squarefree $d\le2y$ is $2d'$
with $d'\le y$ odd), and the two tails at most $2[(\frac1y+\frac12)+(\frac1{2y}+\frac14)]$. For $y\ge1$ the total is at
most $\frac{15}2+\frac32\log y$.
\end{proof}

\begin{lemma}\label{lem:abel}
Let $a_n\ge0$, $P(y)=\sum_{n\le y}a_n=\beta y+E(y)$, and $h$ continuous of bounded variation on $[Y_0,Y_1]$. Then
$|\sum_{Y_0<n\le Y_1}a_nh(n)-\beta\int_{Y_0}^{Y_1}h|\le\sup|E|\cdot(|h(Y_0)|[Y_0>0]+|h(Y_1)|+\mathrm{TV}h)$.
\end{lemma}

\begin{proof}
Integrate $\int h\,dE$ by parts.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:P1}]
Write $U=U_1+S_e+S_o+S_{\rm big}$ with
\begin{gather*}
S_e=\sum_{e\le M}\varphi(2e)U_{2e},\qquad S_o=\sum_{\substack{3\le d\le M\\ d\ \rm odd}}\varphi(d)U_d,\\
S_{\rm big}=\sum_{\substack{M<d<2K-M\\ d\ \rm odd}}\varphi(d)(2K-M-d).
\end{gather*}
(i) $\sum_{e\le M}\varphi(2e)F_e(e/M)=\sum_{e\le M}(\varphi(2e)/e)M\psi_e(e/M)$. Lemmas~\ref{lem:totient}
and~\ref{lem:abel} with $h(u)=M\psi_e(u/M)$ give
\[
\Bigl|K\sum_{e\le M}\varphi(2e)F_e(e/M)-\frac{8\mu^2}{\pi^2}I_eK^3\Bigr|\le KM\eta_e(M)\Bigl(\frac{7\mu}4+3\Bigr),
\]
and~\eqref{eq:UF} adds at most $3\sum_{e\le M}\varphi(2e)\le\frac32M(M+1)$. (ii) The same with $\psi_o$ and $4/\pi^2$; the term $d=1$ is omitted from $S_o$
and is nonnegative, and~\eqref{eq:UF} adds at most $3(M+1)^2/4$. (iii) $h(u)=u(2K-M-u)$ decreases on $[M,2K-M]$ because
$\mu>2/3$, from $2M(K-M)$ to $0$; Lemma~\ref{lem:abel} on $(M,2K-M]$ gives
$|S_{\rm big}-\frac4{\pi^2}I_{\rm big}K^3|\le4M(K-M)\eta_o(2K)$. (iv) $U_1\le c'(M)+2K$.
\end{proof}

\begin{lemma}\label{lem:lip}
$C$ is $8$-Lipschitz on $[2/3,1]$.
\end{lemma}

\begin{proof}
Write $C=\frac8{\pi^2}\int_0^1\min(\mu^3xg,3\mu^2x-\mu(1-\mu))dx+\frac4{\pi^2}\int_0^1\min(\mu^3xg+\mu^2(2-\mu)x-\mu^3x^2,
\mu^3x\tilde g+\mu^2(1-\mu)x)dx+\frac4{\pi^2}I_{\rm big}$. With $0\le xg\le1$ and $0\le x\tilde g\le\frac43$ the
$\mu$-derivatives of the branches lie in $[0,3]$, $[-1,7]$, $[-3,\frac{13}3]$ and $[-1,4]$, and
$I_{\rm big}'=-2(1-\mu^2)$. A minimum of $L$-Lipschitz functions is $L$-Lipschitz, so
$|C'|\le(56+\frac{52}3+\frac{40}9)/\pi^2<8$.
\end{proof}

\subsection{The constants}\label{sec:constants}
For $\mu\in(2/3,1]$ put
\[
D^+(\mu)=C(\mu)+2\cb(\mu)-\mu^2,\qquad
\lambda^+(\mu)=\frac{C(\mu)+\cb(\mu)-\mu^2-\Lambda_\infty(\mu)}{C(\mu)+2\cb(\mu)-\mu^2}.
\]

\begin{proposition}\label{prop:constants}
Let $\mu^*=3193/4000$. Then
\begin{enumerate}
\item $C(\mu^*)=0.487967478406\pm8\cdot10^{-13}$, $D^+(\mu^*)=0.6190862\ldots>0$, and
$\lambda^+(\mu^*)=0.30511034816\pm3\cdot10^{-12}$; in particular $\lambda^+(\mu^*)<\bar\lambda=0.3051103509$, with margin $\bar\lambda-\lambda^+(\mu^*)\approx2.7\cdot10^{-9}$, far larger than the radius $3\cdot10^{-12}$;
\item $C(31/40)=0.4572045186\pm2.3\cdot10^{-11}$, and $\lambda^+(31/40)=0.30582347\ldots$;
\item $\lambda^+(\mu)\ge0.30505$ and $D^+(\mu)>0$ for every $\mu\in[2/3,1]$.
\end{enumerate}
\end{proposition}

\begin{proof}[Method]
Computer-assisted, in ball arithmetic. For rational $\mu$ and each segment $[1/(m+1),1/m]$ with $m<m_0$, both integrands
are minima of explicit quadratics with rational coefficients. The active branch is decided exactly (sign of the
difference quadratic at the ends and at its vertex), the crossing points are roots of rational quadratics enclosed in
balls, and the integrals are evaluated in ball arithmetic. On $[0,1/m_0]$ we use the elementary bounds
$\frac14\le xg(x)\le\frac14+4x$ and $\frac14\le x\tilde g(x)\le\frac14+6x$ ($x\le1/9$), which follow from
Lemma~\ref{lem:chord}; there the even integrand equals $3x-a_\mu$ exactly, and the odd one is enclosed. Part (1)
used $m_0=10^6$ (and $m_0=2\cdot10^4$ as a check); part (2) used up to $10^5$ segments. Part (3) is an adaptive bisection of $[2/3,1]$ into rational intervals;
on each, $C$ is enclosed by its value at the midpoint (computed with $m_0=4000$) $\pm4\cdot$(width)
(Lemma~\ref{lem:lip}), the polynomial parts by
interval arithmetic, and $\lambda^+$ is increasing in $C$ because $\partial\lambda^+/\partial C=(\cb+\Lambda_\infty)/D^{+2}>0$.
\end{proof}

At $\mu^*$: $\cb(\mu^*)=0.3841609$, $\Lambda_\infty(\mu^*)=0.0460357$, $\mu^{*2}=0.6372031$. At $\mu=31/40$: $\cb=0.3685980$,
$\Lambda_\infty=0.0435870$, $D^+=0.5937755$. A table of $\lambda^+$ on a grid:
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lccccccccc}
\toprule
$\mu$ & $2/3$ & $0.70$ & $0.75$ & $0.775$ & $0.79$ & $0.80$ & $0.85$ & $0.90$ & $1$\\
\midrule
$\lambda^+$ & .33056 & .31886 & .30826 & .30582 & .30520 & .30511 & .30836 & .31695 & .34612\\
\bottomrule
\end{tabular}
\end{center}

\section{\texorpdfstring{Proof of Theorem~\ref{thm:F}}{Proof of Theorem F}}\label{sec:assembly}

\begin{theorem}\label{thm:criterion}
Let $t=a/s>2$ in lowest terms with $\Dt$ not a square and $\xt>2$. If
\[
\crit(t,\mu_0):=2\lambda^+(\mu_0)+\frac{\log s}{\log\xt}<1
\]
for some $\mu_0\in(2/3,1)$ with $D^+(\mu_0)>0$, then $Z_3(t)$ is irrational.
\end{theorem}

\begin{proof}
\emph{The path.} Let $M(K)$ be the largest odd integer $\le\mu_0K$ and $\mu_K=M(K)/K$. Then $|\mu_K-\mu_0|\le2/K$,
$M(K+1)-M(K)\in\{0,2\}$ (because $\mu_0<1$), $K-M(K)\to\infty$, and for $K\ge K_1(\mu_0)$:
$2K/3<M\le K$, $3M\ge2K+2$ and $M\le2K-3$. So Theorems~\ref{thm:B}, \ref{thm:CB}, \ref{thm:MP}, \ref{thm:P1}
and~\ref{thm:P2} apply.

\emph{Hypothesis.} Suppose $Z_3(t)\in\QQ$. By~\eqref{eq:Z3}, $\Xi_t=s^3Z_3(t)/(\Dt\sqrt{\Dt})=\varrho\sqrt{\Dt}$ with
$\varrho=s^3Z_3(t)/\Dt^2\in\QQ$; let $\kappa_0=\den(\varrho)$.

\emph{Good $K$.} By Corollary~\ref{cor:N} (with $x=\xt$) there are infinitely many $K$ with
$\Delta_{K,M(K)}(\xt;\Xi_t)\ne0$; in particular $\Delta_{K,M(K)}\ne0$. For such $K\ge K_1$ let $\Pt$ be the polynomial of
Lemma~\ref{lem:Pt} with $B_d=B(K,M,d)$ (Theorem~\ref{thm:B}). Then $\Pt(\xt,\Xi_t)\ne0$, and Lemma~\ref{lem:norm} (with
$N=\Dtil$, using Lemma~\ref{lem:Pt}(1),(2)) and Theorem~\ref{thm:tailPt} (for $K$ so large that $\xt\ge2K/(K-1)$) give
\[
0\le\Dtil(\log s-\log\xt)+2\Bigl[(\Dtil-\mathrm{ord})\log\xt+\frac{\mathrm{ord}}{K-1}+E'\Bigr]+2K\log\kappa_0 .
\]
\emph{Substitution.} Insert $\Dtil=c_B+2\dinf-KM(M+1)$ and $\mathrm{ord}=\dinf+\vartheta$ (Lemma~\ref{lem:Pt}). The
right-hand side becomes
\begin{multline*}
c_B(\log s+\log\xt)+\dinf\Bigl(2\log s+\frac2{K-1}\Bigr)-2\vartheta\Bigl(\log\xt-\frac1{K-1}\Bigr)\\
-KM(M+1)(\log s+\log\xt)+2E'+2K\log\kappa_0 .
\end{multline*}
The coefficients of $c_B$ and $\dinf$ are positive, and that of $-\vartheta$ is positive for $K>1+1/\log\xt$. So we may
insert the upper bounds $c_B\le U$~\eqref{eq:cBU}, $\dinf\le\CB$ (Theorem~\ref{thm:CB}) and the lower bound
$\vartheta\ge\Lambda$ (Theorem~\ref{thm:MP}); no bound on $\mathrm{ord}$ itself is needed. This gives $0\le\mathfrak B(K)$
with
\begin{multline*}
\mathfrak B(K)=U(\log s+\log\xt)+\CB\Bigl(2\log s+\frac2{K-1}\Bigr)-2\Lambda\Bigl(\log\xt-\frac1{K-1}\Bigr)\\
-KM(M+1)(\log s+\log\xt)+2E'+2K\log\kappa_0 .
\end{multline*}
\emph{Error terms.} Along the path:
\begin{itemize}
\item $U\le C(\mu_K)K^3+O(K^2\log K)$ (Theorem~\ref{thm:P1}) and $|C(\mu_K)-C(\mu_0)|K^3\le16K^2$ (Lemma~\ref{lem:lip});
\item $\CB=\cb(\mu_K)K^3+O(K^2)$ (Theorem~\ref{thm:P2}), $\Lambda\ge\Lambda_\infty(\mu_K)K^3-O(K^2)$
(Theorem~\ref{thm:MP}) and $KM(M+1)=\mu_K^2K^3+O(K^2)$; the polynomials $\cb$, $\Lambda_\infty$, $\mu^2$ are Lipschitz, so
$\mu_K$ may be replaced by $\mu_0$ at a cost $O(K^2)$;
\item $(\CB+\Lambda)/(K-1)=O(K^2)$ and $2K\log\kappa_0=O(K)$;
\item $E'=O(K^2\log^3K)$: by Lemma~\ref{lem:Xr}, $K\log(1+X(1-1/K))=O(K\log K)$; by Lemma~\ref{lem:height},
$\log H(\Pt)\le|m_0|/K+\sum_d|B_d|\beta_d+\log\max|\Delta|$, where $|m_0|\le\max(KM(M+1),\CB)\le3K^3$
(Corollary~\ref{cor:mirror}, Theorem~\ref{thm:CB}), $\log\max|\Delta|=O(K^2\log K)$ (Lemma~\ref{lem:torus}), and, by
Remark~\ref{rem:Bsize}, $B_d=0$ for $d>2K$ and
$\sum_{d\le2K}|B_d|\beta_d\le14\sum_{d\le2K}(K^2/d+K)\bigl(\varphi(d)/K+\tau(d)\log(2K+2)\bigr)=O(K^2\log^3K)$, using
$2^{\omega(d)}\le\tau(d)$, $\sum_{d\le N}\tau(d)/d\le(1+\log N)^2$ and $\sum_{d\le N}\tau(d)\le N(1+\log N)$.
\end{itemize}
Hence $\limsup_K\mathfrak B(K)/K^3\le\mathfrak B_\infty$ with
\begin{align*}
\mathfrak B_\infty&=(C+2\cb-\mu_0^2)\log s+(C-\mu_0^2-2\Lambda_\infty)\log\xt\\
&=D^+(\mu_0)\log\xt\,\bigl(\crit(t,\mu_0)-1\bigr),
\end{align*}
all functions taken at $\mu_0$ (the identity uses $C-\mu^2-2\Lambda_\infty=2(C+\cb-\mu^2-\Lambda_\infty)-D^+$). By
hypothesis $\mathfrak B_\infty<0$, so $\mathfrak B(K)<0$ for all large $K$, which contradicts $0\le\mathfrak B(K)$ for the
infinitely many good $K$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:F}]
Let $a,s$ be coprime with $a>s^{1+\gamma}+s^{1-\gamma}$. Then $a>2s$, $\xt>s^\gamma\ge1$, and $\xt>2$ (for $s=1$, $a\ge3$
gives $\xt\ge(3+\sqrt5)/2$; for $s\ge2$, $\xt>2^\gamma>5$). $\Dt$ is not a square (Remark~\ref{rem:bb}). Take
$\mu_0=\mu^*$. By Proposition~\ref{prop:constants}, $D^+(\mu^*)>0$ and $\lambda^+(\mu^*)<\bar\lambda$, so
$1-2\lambda^+(\mu^*)>1/\gamma$ and
\[
\crit(t,\mu^*)<1\iff\log\xt>\frac{\log s}{1-2\lambda^+(\mu^*)},
\]
which holds since $\log\xt>\gamma\log s$ (for $s=1$ trivially). Theorem~\ref{thm:criterion} applies.
\end{proof}

For $t=13/2$ the parameter $\mu_0=31/40$ already suffices: $\crit=2\cdot0.3058235+\log2/\log\xt=0.98688$, against
$0.98545$ at $\mu^*$.

\begin{remark}[Limits of the bounds]\label{rem:limits}
By Proposition~\ref{prop:constants}(3), $\crit(t,\mu)\ge2\cdot0.30505+\log s/\log\xt$ for every $\mu\in[2/3,1]$. When
this exceeds $1$, the inequality $\mathfrak B_\infty<0$ fails for every admissible $\mu$; this happens for $t=11/2$,
$9/2$, $7/2$ ($\crit\ge1.02517$, $1.08794$, $1.20825$), and for all $a$ up to the values in the last column of the table in
Section~\ref{sec:intro}. These are statements about the bounds $c_B\le U$, $\dinf\le\CB$ and $\vartheta\ge\Lambda$, not
about $Z_3$ or about the determinants. The first two bounds leave slack of order $K^3$
(Section~\ref{sec:numerics}).
\end{remark}

\section{Numerical checks and controls}\label{sec:numerics}

Nothing in this section is used in the proof, except the certified constants of Proposition~\ref{prop:constants}. Exact
computations use rational arithmetic (python-flint), and real values are certified in ball arithmetic unless stated
otherwise.

\subsection{Exact checks of the ingredients}
\begin{itemize}
\item \emph{Mirror identity.} Lemma~\ref{lem:mirror} holds exactly in 140 cases ($x\in\{3,\frac52,7,\frac{13}4\}$,
$2\le K\le8$, all odd $M\le2K-1$). With the window shifted to $\ell+1$ it fails in all 140.
\item \emph{The polynomial $\Pt$.} For all odd $M\le K$ with $4\le K\le11$, and for $(K,M)=(12,9)$, $(13,9)$, $(14,9)$,
$(14,11)$, $\Delta_{K,M}$ was computed exactly over $\QQ(x)$. In every case: $n_d\le B(K,M,d)$ for all
$d\le4K+2M+10$ (317 nonzero pairs with equality); $\Pt\in\ZZ[x][X]$ with $\deg_x\Pt=\Dtil$, lowest $x$-order $0$, and
reciprocity; $m_0+\dinf=KM(M+1)$; $\dinf\le\CB$, with equality in 20 cases; and $\vartheta\ge\Lambda$, with smallest
slack $8.67$. Negative exponents occur, e.g.\ $n_2=-32=K(M-K+3)$ and $n_4=-4$ at $(8,1)$, $n_2=-28$ at $(14,9)$.
In a separate build of $39$ cases with $K\le14$, lowering any $B_d$ at which $n_d=B_d$ by one destroys integrality, and lowering it at any other $d$ does not.
\item \emph{Theorem~\ref{thm:B} at larger $K$.} Against $n_d$ computed modulo primes for 331 pairs $(K,M)$ with
$M\le K$: no violation; $8604$ of the $9820$ nonzero pairs $(K,M,d)$ are equalities.
\item \emph{Lemma~\ref{lem:V} and Lemma~\ref{lem:decomp}} were checked exactly in $\QQ(\zeta)((\varpi))$ on random
Laurent polynomials and on all entries for $K\le10$, $d\in\{2,3,4,5,6,7,10\}$: no violation, with the bounds often
attained.
\item \emph{Lemma~\ref{lem:MP}.} The exact mixed entries for $K\le28$ (all odd $M$) and for $K\le64$ (three values of $\mu$)
satisfy the bound, which is attained entrywise in 430 of the 432 pairs $(K,M)$; the inequality between the entry bounds
of Lemma~\ref{lem:entry} and $\chi_-+\chi_+$ was checked for all $K\le200$. A stronger bound,
$v(G_{\rm mp}(i,j))\ge\lfloor(j-i+1+\varepsilon)^2/3\rfloor$ for $j\ge i$, holds for all $111{,}929$ mixed entries with
$3\le K\le40$; we do not use it.
\item \emph{Lemma~\ref{lem:norm}} holds exactly for 839 random reciprocal $P$ over 14 fields (including $s=6,12,30$ and
class numbers $2,4,6$ with $\fa$ non-principal). A lattice-reduction search for reciprocal $P$ with small
$|P(\xt,\varrho\sqrt{\Dt})|$ found cases of equality, e.g.\ for $t=14/3$.
\item \emph{Theorems~\ref{thm:P1} and~\ref{thm:P2}.} The two-sided bound of Theorem~\ref{thm:P2} holds for all 299
admissible pairs with $K\le60$. Exact $U$ and $c_B$ were computed up to $K=1800$; the deviation $U-C(\mu)K^3$ is about
$0.89K^2$ at $\mu=0.775$, far below $E_{\rm up}$.
\end{itemize}

\subsection{\texorpdfstring{Nonvanishing at $t=13/2$}{Nonvanishing at t = 13/2}}
$\Delta_{K,M}(x_{13/2};\Xi_{13/2})\ne0$ was certified in ball arithmetic at all $819$ points $K\le40$, odd $M\le2K-1$,
except $(K,M)=(2,1)$, where $\Delta_{2,1}\equiv0$ (because $\nu_{-1}=\nu_0=0$). A second implementation, from the moment
series with rigorous tail bounds, certifies all $208$ points with $K\le20$ and the $38$ points of the path with $K\le40$.

\subsection{\texorpdfstring{Finite $K$ at $t=13/2$}{Finite K at t = 13/2}}
The $K^3$-polynomial part $\mathfrak B_0=\mathfrak B-2(\CB+\Lambda)/(K-1)-2E'-2K\log\kappa_0$, with the exact $c_B$ (not $U$),
$\CB$ and $\Lambda$, along $M(K)$ = largest odd $\le0.775K$:
\begin{center}
\small
\begin{tabular}{rrrrrrrr}
\toprule
$K$ & $M$ & $\CB/K^3$ & $\Lambda/K^3$ & $c_B/K^3$ & $\lambda^+$ & $\crit$ & $\mathfrak B_0/K^3$\\
\midrule
60 & 45 & 0.35976 & 0.03860 & 0.44113 & 0.31980 & 1.01483 & $+0.01604$\\
100 & 77 & 0.37005 & 0.04156 & 0.45984 & 0.31323 & 1.00169 & $+0.00187$\\
200 & 155 & 0.37100 & 0.04386 & 0.46151 & 0.30743 & 0.99009 & $-0.01097$\\
400 & 309 & 0.36813 & 0.04294 & 0.45604 & 0.30750 & 0.99023 & $-0.01071$\\
800 & 619 & 0.36836 & 0.04352 & 0.45649 & 0.30607 & 0.98738 & $-0.01384$\\
1600 & 1239 & 0.36848 & 0.04356 & 0.45674 & 0.30582 & 0.98687 & $-0.01440$\\
$\infty$ & & 0.36860 & 0.04359 & $0.45720^\dagger$ & 0.30582 & 0.98688 & $-0.01439$\\
\bottomrule
\end{tabular}
\end{center}
$^\dagger$In the row $\infty$ this entry is $C(0.775)=\lim U/K^3$, the limit of the upper bound of Theorem~\ref{thm:P1},
not of $c_B/K^3$; the entries $\lambda^+$, $\crit$ and $\mathfrak B_0/K^3$ of that row are computed from it. The exact
$c_B/K^3$ tends to $\approx0.45698$ [numerical] (see ``Slack'' below). The polynomial part is negative from $K\approx200$ on. The proved $E'$ is much larger: extrapolating its size suggests
that it is dominated only for $K$ of order $2$--$3\cdot10^4$ [heuristic]. The proof is a limit argument and does not need
an explicit $K_0$.

\subsection{\texorpdfstring{The control $t=11/2$}{The control t = 11/2}}
Every step through Section~\ref{sec:psum} concerns the universal $\Delta_{K,M}\in\QQ(x)[X]$ and does not involve $t$. The
norm step also holds at $t=11/2$: $s^{\Dtil}\kappa_0^{2K}\Nm(\alpha)\in\ZZ$ was checked exactly, and $\fa$ is a
non-principal ideal of norm $2$. The argument fails only at the final inequality: $\crit(11/2,\mu)\ge1.02517$ for every
$\mu\in[2/3,1]$, and $\crit\ge1.0299$ at every finite $(K,M)$ tried.

\subsection{Controls}
Each of the following modifications makes a conclusion false, and the proof fails at the step named.
\begin{itemize}
\item \emph{Finitely many atoms} ($\nu_k$ replaced by $k(k+1)\sum_{n\le J}x^{-n(2k+1)}$, pole values by
$2x^a(S_{a+J}-S_a)$): $\Delta\equiv0$ for $K>3J$ (exact, $J=1,2,3$). Fails at Lemma~\ref{lem:irrational}: the transform
is rational. Keeping only $J$ of the atoms $n\ge1$ (which give $\nu_k$, $k\ge0$) and the
true $\nu_k$, $k\le-2$, also kills the path ($J=1$, $x=3$, $7\le K\le11$, exact), and the proof
fails at the outer half of Lemma~\ref{lem:irrational}.
\item \emph{Perturbed series} $X(y)+10^{-3}$: entries of valuation about $-j^2$ appear (e.g.\ $-100$ against $42$ at
$(K,M)=(16,11)$). Fails at Lemma~\ref{lem:step0}(a), so Lemma~\ref{lem:MP} and Theorem~\ref{thm:tailPt} break.
\item \emph{Planted evaluation} $L'(h)=L(h)+h(2)$: the bound $A_{\rm RR}$ fails (e.g.\ $n_4=11>6$ at $(K,M)=(12,7)$), exactly at
the entries with $\Omega_{ij}>0$. Fails at Lemma~\ref{lem:V}(a): the point $u=2$ is not a cluster point. The bounds of
Propositions~\ref{prop:rows}--\ref{prop:extras} survive, as they should.
\item \emph{Double poles} $\nu'_k=k(k+1)/(x^{2k+1}-1)^2$: Proposition~\ref{prop:extras} fails (e.g.\ $20>16$ at $(8,5,3)$),
at the input $v(L(Q))\ge-1$.
\item \emph{A pole planted at $\zeta_d$} (entries multiplied by $1/\Phi_d$ in a rank-one term): the row count and the
cluster bound fail by exactly one.
\item \emph{Off-centre window} $\ell+1$: Lemma~\ref{lem:mirror} fails (step 4 of its proof).
\item \emph{Wrong density} $6/\pi^2$ for odd $d$ in Theorem~\ref{thm:P1}: $U/K^3-C_{\rm wrong}\to-0.118$. Fails at
Lemma~\ref{lem:totient}.
\item \emph{Tangent line} $(18\mu-4)/27$ in place of $\cb$: the remainder in Theorem~\ref{thm:P2} becomes
$(3\mu-2)^3K^3/432$, of order $K^3$. Fails at the evaluation of $\int f$.
\item \emph{Rational $X$}: $\sigma$ fixes $X$, and $|\Pt(\xt,\frac13)|\xt^{-\Dtil}\ne|\Pt(1/\xt,\frac13)|$ in all cases
tried. Fails at $\sigma(\Xi)=-\Xi$ in Lemma~\ref{lem:norm}.
\item \emph{Rational $\xt$} ($t=p/q+q/p$, e.g.\ $10/3$, $13/6$): the norm inequality survives formally with $s=pq$, but
$s\ge\xt$ gives $\crit\ge1+2\lambda^+$. Fails at the final inequality; the conjugate place coincides with the real one.
\end{itemize}

\subsection{Slack}
At $\mu=0.775$ the true values are smaller than the bounds: $\lim c_B/K^3\approx0.45698$ against $C=0.45720$ (the
savings $\delta$ of Lemma~\ref{lem:R}, about $0.00023K^3$), and $\dinf\approx0.3626K^3$ against $\CB\approx0.3686K^3$
[numerical extrapolation].

\section{Open problems}\label{sec:open}

\begin{enumerate}
\item \emph{$t=11/2$, $9/2$, $7/2$.} These need $\lambda<0.29246$, $0.26108$ and $0.20092$ respectively (from
$2\lambda+\log2/\log\xt<1$); our bounds give $\lambda^+\ge0.30505$. A different construction, or bounds that capture the
true sizes of $c_B$, $\dinf$ and $\vartheta$, would be needed. Their slack (Section~\ref{sec:numerics}) is not enough for
$11/2$.
\item \emph{The savings of Lemma~\ref{lem:R}.} We drop $\delta\ge0$. Near $\mu^*$ the exact $(U-c_B)/K^3$ is about
$0.00022$, which would lower $\lambda^+$ by about $2.5\cdot10^{-4}$ [numerical]. Proving this to order $K^3$ would
extend Theorem~\ref{thm:F} for $s\ge5$, but not to $t=11/2$.
\item \emph{Effectivity.} An explicit $K_0$, or bounded gaps between the $K$ with $\Delta_{K,M(K)}(\xt;\Xi_t)\ne0$ in
Theorem~\ref{thm:N}.
\item \emph{Rational $\xt$ with $q\ge2$}, such as $t=13/6$: neither the present argument nor that of \cite{KriB} applies.
\item The conjecture of \cite{KriB}: $Z_3(t)\notin\QQ$ for every rational $t\ge2$.
\end{enumerate}

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop and check the proofs, to run the numerical checks and the certified computations,
and to draft this text. The author directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}